\documentclass[11pt,letterpaper]{article}
\pdftrailerid{}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,microtype}
\usepackage[hmargin=1.04in,top=0.94in,bottom=1in]{geometry}
\usepackage{xcolor}
\definecolor{ink}{HTML}{184D63}
\usepackage{hyperref}
\hypersetup{colorlinks=true,linkcolor=ink,citecolor=ink,urlcolor=ink,pdftitle={Nesting and one-arm exponents of critical random-cluster models on the square lattice: a second proof through the height function},pdfauthor={Yan Ru Pei},pdfkeywords={random-cluster model, FK percolation, nesting of loops, one-arm exponent, large deviations, six-vertex model, Gaussian free field}}
\newcommand{\E}{\mathbb E}
\newcommand{\Prob}{\mathbb P}
\newcommand{\R}{\mathbb R}
\newcommand{\Z}{\mathbb Z}
\newcommand{\N}{\mathbb N}
\newcommand{\1}{\mathbf 1}
\newcommand{\fk}{\phi}
\newcommand{\cE}{\mathcal E}
\newcommand{\cC}{\mathcal C}
\newcommand{\cG}{\mathcal G}
\newcommand{\cS}{\mathcal S}

\newcommand{\tP}{\widetilde{\mathbb P}}
\newcommand{\tE}{\widetilde{\mathbb E}}
\newcommand{\dd}{\,\mathrm d}
\DeclareMathOperator{\Int}{int}
\DeclareMathOperator{\dist}{dist}

\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{doi:\nolinkurl{#1}}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}
\allowdisplaybreaks[2]
\makeatletter\g@addto@macro\bfseries{\boldmath}\makeatother

\title{\bfseries Nesting and one-arm exponents of critical\\ random-cluster models on the square lattice:\\ a second proof through the height function}
\author{Yan Ru Pei\\[2pt]\small\href{mailto:yanrpei@gmail.com}{\texttt{yanrpei@gmail.com}}}
\date{December 22, 2026\\[2pt]\normalsize\href{https://doi.org/10.5281/zenodo.25556989}{doi:10.5281/zenodo.25556989}}
\begin{document}
\maketitle
\begin{abstract}
For the critical random-cluster model on $\Z^2$ with cluster weight $1\le q<4$, let $N(r,R)$ be the number of interface loops that surround the ball of radius $r$ and stay in the ball of radius $R$. We give a second proof that $\E[s^{N(r,R)}]$ is a power of $r/R$ with an explicit exponent for $0<s\le2/\sqrt q$, and that the one-arm exponent is $(8-\kappa)(3\kappa-8)/(32\kappa)$, where $\sqrt q=-2\cos(4\pi/\kappa)$; this is $5/48$ for bond percolation. The exponents are not new: they are in two preprints of the OpenAI Math Release, from which the one-arm estimate also follows with the same uniformity. Our proof goes through the Gaussian limit of the height function of the six-vertex model. It uses no convergence of interfaces, and it is uniform over annuli. We also record the asymptotics of the mean of $N(1,n)$, which is $(2\sqrt3\,\pi)^{-1}\log n$ to leading order for bond percolation, and large-deviation bounds at speed $\log n$ that match on an explicit range. The Gaussian limit comes from two unrefereed preprints. An appendix lists the statements we use, the repairs their proofs need, and how they were checked. A supplement proves two propositions for one of the preprints: a variational principle that is quoted there from the literature, and a replacement for one lemma.
\end{abstract}

\section{Introduction}

This paper gives a second proof of the nesting exponents and of the one-arm exponent of the critical random-cluster model on $\Z^2$ with cluster weight $1\le q<4$. The proof goes through the Gaussian limit of the height function of the six-vertex model. It uses no convergence of interfaces, and its conclusions are uniform over annuli.

The paper contains no new exponent. The nesting exponents are in \cite[(5.6)]{OAI223b}, the one-arm exponent is in \cite[Lemma~5.4]{OAI223b}, and its value $5/48$ for bond percolation on $\Z^2$ is also in \cite[Corollary~1.3]{OAI223a}. These are AI-produced, unrefereed manuscripts of the OpenAI Math Release. Two of our four results, Theorem~\ref{thm:arm} on the one-arm exponent and Corollary~\ref{cor:mean} on the mean number of loops, are already contained in \cite{OAI223b}: they follow from its statements by short arguments, with the same uniformity over annuli (Section~\ref{subsec:known}). Both proofs take the constant in the exponents from the same Gaussian limit \cite{OAI225}. We also record large-deviation bounds. We have not found the asymptotics of the mean or the large-deviation bounds stated for $\Z^2$; for a fixed inner radius they also follow from \cite[(5.6)]{OAI223b}. The constant in the mean was predicted by Cardy and Ziff \cite{CardyZiff}, and the rate function is that of Miller, Watson and Wilson \cite{MWW}.

\subsection{Results}

Fix $1\le q<4$. Let $\fk$ be the infinite-volume critical random-cluster measure on $\Z^2$ with cluster weight $q$ and edge parameter $\sqrt q/(1+\sqrt q)$, and write $\E$ for its expectation. Draw the interfaces between primal and dual clusters. They form a collection of closed loops on the medial lattice. Let $B_r$ be the closed Euclidean ball of radius $r$ about the origin. For $1\le r\le R$ let
\[
 N(r,R)=\#\{\text{loops that surround }B_r\text{ and are contained in }B_R\}.
\]
Put
\[
 \lambda=\arccos\frac{\sqrt q}2\in\Bigl(0,\frac\pi3\Bigr],\qquad
 \kappa=\frac{4\pi}{\pi-\lambda}\in(4,6],\qquad
 a=\frac{\kappa}{8\pi^2}=\frac1{2\pi(\pi-\lambda)} .
\]
For $0<s\le2/\sqrt q$ let $u(s)=\arccos(s\sqrt q/2)\in[0,\pi/2)$, so that $u(1)=\lambda$.

\begin{theorem}[Nesting exponents]\label{thm:main}
Let $1\le q<4$ and $0<s\le2/\sqrt q$. Then
\[
 \E\bigl[s^{N(r,R)}\bigr]=\Bigl(\frac rR\Bigr)^{\gamma(s)+o(1)},\qquad \gamma(s)=a\bigl(u(s)^2-\lambda^2\bigr),
\]
as $R/r\to\infty$, uniformly over $1\le r\le R$.
\end{theorem}

Uniformity means that for every $\varepsilon>0$ there is $A=A(\varepsilon,s,q)$ such that $|\log\E[s^{N(r,R)}]+\gamma(s)\log(R/r)|\le\varepsilon\log(R/r)$ whenever $r\ge1$ and $R\ge Ar$. We claim no uniformity in $s$.

\begin{corollary}[Mean number of loops]\label{cor:mean}
Let $1\le q<4$. As $R/r\to\infty$, uniformly over $1\le r\le R$,
\[
 \E[N(r,R)]=(\nu+o(1))\log\frac Rr,\qquad \nu=\frac{\kappa\lambda}{4\pi^2\tan\lambda}.
\]
For bond percolation on $\Z^2$, $\nu=\dfrac1{2\sqrt3\,\pi}$.
\end{corollary}

For the large deviations let $\theta_{\max}=\log(2/\sqrt q)>0$ and
\[
 \Lambda(\theta)=-\gamma(e^\theta)\quad(\theta\le\theta_{\max}),\qquad
 J(x)=\sup_{\theta\le\theta_{\max}}\bigl(\theta x-\Lambda(\theta)\bigr)\quad(x\in\R).
\]

\begin{theorem}[Large deviations]\label{thm:ld}
Let $1\le q<4$, let $r_n\ge1$ and $R_n/r_n\to\infty$, and put $\ell_n=\log(R_n/r_n)$ and $X_n=N(r_n,R_n)/\ell_n$. For every closed $F\subset\R$ and every open $G\subset\R$,
\begin{align}
 \limsup_{n\to\infty}\ell_n^{-1}\log\fk[X_n\in F]&\le-\inf_{x\in F}J(x),\label{eq:ldu}\\
 \liminf_{n\to\infty}\ell_n^{-1}\log\fk[X_n\in G]&\ge-\inf\bigl\{J(x):x\in G,\ 0<x<\tfrac{\kappa}{4\pi^2}\bigr\}.\label{eq:ldl}
\end{align}
The function $J$ is convex, it vanishes only at $\nu$, and $J=\infty$ on $(-\infty,0)$. For $0<x<\kappa/(4\pi^2)$ let $u\in(0,\pi/2)$ be the solution of $x=\frac{\kappa}{4\pi^2}\,u\cot u$. Then
\begin{equation}\label{eq:J}
 J(x)=x\log\frac{\cos u}{\cos\lambda}+\frac{\kappa}{8\pi^2}\bigl(u^2-\lambda^2\bigr).
\end{equation}
\end{theorem}

The two bounds match for densities of loops between $0$ and $\kappa/(4\pi^2)$. We have no lower bound for densities of $\kappa/(4\pi^2)$ or more, and we do not claim that \eqref{eq:ldu} is sharp there.

Let $\Lambda_n=[-n,n]^2$, and let $\pi_1(r,R)=\fk[\Lambda_r\leftrightarrow\partial\Lambda_R]$ for integers $1\le r<R$.

\begin{theorem}[One-arm exponent]\label{thm:arm}
Let $1\le q<4$ and
\[
 \xi_1=\frac{(8-\kappa)(3\kappa-8)}{32\kappa}.
\]
As $R/r\to\infty$, uniformly over integers $1\le r<R$, $\pi_1(r,R)=(r/R)^{\xi_1+o(1)}$. Moreover $\fk[0\leftrightarrow\partial\Lambda_n]=n^{-\xi_1+o(1)}$ as $n\to\infty$.
\end{theorem}

The values at $q=1,2,3$ are $\xi_1=5/48$, $1/8$ and $2/15$.

\subsection{Earlier work and what is different}\label{subsec:known}

\emph{Square lattice.} For a fixed inner radius, and up to the exact definition of the count, Theorem~\ref{thm:main} is \cite[(5.6)]{OAI223b}, for the same $q$ and $s$. The one-arm estimate \cite[Lemma~5.4]{OAI223b} holds for the same $q$ up to constant factors, which is sharper than Theorem~\ref{thm:arm}. For a fixed inner radius, Corollary~\ref{cor:mean} and Theorem~\ref{thm:ld} follow from \cite[(5.6)]{OAI223b} by the short arguments of Section~\ref{sec:ld}.

\emph{Other settings.} The formula for $\gamma(s)$ is the Coulomb gas prediction \cite[(30)]{CardyZiff}, from which Cardy and Ziff derive the constant of Corollary~\ref{cor:mean} in their (31). The formula for $\xi_1$ is a Coulomb gas prediction of den Nijs \cite{denNijs}; we rely on the account in \cite[Table~1 and Section~3]{AA}, where it is stated through the fractal dimension $2-\xi_1$ of the clusters. For percolation, Lawler, Schramm and Werner \cite{LSW} credit the conjecture of the value $5/48$ to several papers, among them Nienhuis \cite{Nienhuis}. For $q=2$ the exponent $1/8$ is classical. Wu \cite{Wu} showed that the critical Ising two-point function decays like the power $-1/4$ of the distance along a row, see also \cite[p.~3]{DCP}, and with \cite[Theorem~1.9 and Proposition~2.3]{DM} this gives $\pi_1(r,R)\asymp(r/R)^{1/8}$. In the continuum, the law of the conformal radii of the loops of a conformal loop ensemble is due to Schramm, Sheffield and Wilson \cite{SSW}, and on the range $0<x<\kappa/(4\pi^2)$ the function \eqref{eq:J} is the rate function for extreme nesting in \cite[(1.3)--(1.4)]{MWW}. For critical site percolation on the triangular lattice the exponent $5/48$ is due to Lawler, Schramm and Werner \cite{LSW}, the asymptotics of the mean are due to Yao \cite{Yao16}, and a lower large-deviation bound is in \cite{Yao18}. The route from the Baxter--Kelland--Wu coupling and the Gaussian limit of the height function to the one-arm exponent is not new either. Chen et al.\ \cite{Chen} carry it out for $q=4$, and \cite[Section~3.1]{DKLM} announces the one-arm exponent for all $1\le q\le4$ in work in preparation by most of the authors of \cite{Chen}, which was not available when we wrote this. We leave out $q=4$ because we checked the Gaussian limit only for $c<2$.

\emph{The proof.} As we read it, the proof of \cite[(5.6)]{OAI223b} starts from small neutral charges, uses estimates for the row transfer matrix, and continues analytically in the charge. Here each $s$ is treated directly, with real charges placed on circles. The only fact about the height function that enters is the Gaussian limit of its averages over circles. The rest consists of crossing estimates for the random-cluster model. Two steps are the same in both proofs. A symmetry of the loop weight fixes the linear term of the exponent, and the constant $a$ comes from the Gaussian limit of the height function: \cite[(5.7)]{OAI223b} takes it from the covariances in \cite[Theorem~1.1(3)]{OAI225}. So the two proofs are not independent.

\emph{Uniformity.} Our statements are uniform over annuli. For the nesting exponents this does not follow directly from \cite[(5.6)]{OAI223b}, whose error $o(\log R)$ need not be small compared with $\log(R/r)$. For the one-arm exponent it does follow from earlier work: \cite[Lemma~5.4]{OAI223b} and quasi-multiplicativity \cite[Proposition~2.3]{DM} give $\pi_1(r,R)\asymp(r/R)^{\xi_1}$. In the same way \cite[Proposition~5.2]{OAI223b} and Proposition~\ref{prop:one}(b) give uniform estimates of $\E[s^{N(r,R)}]$ for $s$ near $1$, and hence Corollary~\ref{cor:mean}.

\emph{Interfaces.} Neither our proof nor, as we read it, that of \cite[(5.6)]{OAI223b} uses convergence of interfaces. The proof of \cite[Lemma~5.4]{OAI223b}, as written, does. For the weaker form $n^{-\xi_1+o(1)}$ this is not essential, since \cite[(5.6)]{OAI223b} together with \cite[Corollary~2]{PeiFew} gives it as well.

\begin{remark}\label{rem:eta}
For $1<q<4$ the scaling relations of Duminil-Copin and Manolescu \cite[Theorems~1.9 and~1.10]{DM} turn $\xi_1$ into the critical exponents $\eta=2\xi_1$ and $\delta=(2-\xi_1)/\xi_1$. We stated these in \cite[Corollary~1.3]{PeiThermal}, taking $\xi_1$ from \cite{OAI223b}. Theorem~\ref{thm:arm} can replace that input.
\end{remark}

\subsection{Inputs and their status}\label{subsec:status}

The proof uses four kinds of input.
\begin{enumerate}
\item[(i)] Refereed results on the critical random-cluster model: uniqueness of the infinite-volume measure \cite{DST}, crossing estimates that are uniform in the boundary condition, and polynomial mixing \cite{DM}.
\item[(ii)] The Baxter--Kelland--Wu coupling with the six-vertex model \cite{BKW}, in the form proved by Lis \cite{Lis}.
\item[(iii)] The Gaussian limit of the six-vertex height function, \cite[Theorem~1.1(1)]{OAI225}, for six-vertex weights $a=b=1$ and $\sqrt3\le c<2$. Its proof uses results of Duminil-Copin, Kozlowski, Lammers and Manolescu \cite{DKLM}. Both are unrefereed preprints. The first is AI-produced and part of the OpenAI Math Release, so our proof is not independent of that release. The proof uses neither \cite{OAI223a} nor \cite{OAI223b}.
\item[(iv)] Three earlier preprints of ours, also unrefereed: uniqueness of the zero-slope six-vertex phase \cite{PeiUnique}, which identifies the six-vertex measures in (ii) and (iii); a comparison of loop counts with the one-arm event \cite{PeiFew}; and the lattice identity of Appendix~\ref{app:electric}, which was first written in \cite{PeiCoulomb}.
\end{enumerate}

We checked the parts of \cite{OAI225} and \cite{DKLM} that are used for $\sqrt3\le c<2$. The checks were made with AI tools, and no person has repeated them. They found steps that need repair or replacement, but no error in the statements we use at fixed $c$. Appendix~\ref{app:input} gives the statements, the repairs, and what a reader still has to take on trust. The supplement \cite{PeiSupplement} proves two propositions for \cite[Theorem~4.3]{DKLM}: one gives a direct proof of a variational principle that is quoted there from the literature, and the other replaces one lemma.

\subsection{Idea of the proof}\label{subsec:idea}

For real $t$ put
\[
 c(t)=\frac{\cos(\lambda+t)}{\cos\lambda}.
\]
Place charges $t_i$ of total $0$ on small circles. In the Baxter--Kelland--Wu coupling the characteristic function of the height, tested against the charges, equals the expectation of a product over loops, in which a loop that encloses total charge $t$ has weight $c(t)$. We use three charges: $t$ at $x$, $-2\lambda-t$ at $y$, and $2\lambda$ far away. Since
\[
 c(-2\lambda-t)=c(t),\qquad c(-2\lambda)=c(0)=1,
\]
a loop around $x$ alone or $y$ alone has weight $c(t)$, and a loop around both has weight $1$. So the dependence of the expectation on $d=|x-y|$ should be that of $\E[c(t)^{N(1,d)}]^2$. In the Gaussian limit the dependence on $d$ is exactly $d^{-2a t(t+2\lambda)}$. This gives the exponent $a(t^2+2\lambda t)=a((t+\lambda)^2-\lambda^2)$, which is $\gamma(s)$ for $s=c(t)$.

Two points need work. The first is to separate the contributions of the two points and of different scales. Loops are not local, and an arbitrary configuration near an annulus can force many of them to cross it. We therefore bound crossing numbers under the measure tilted by the loop weights themselves (Lemma~\ref{lem:tilt}), and this makes a sharp cut at any scale possible (Lemma~\ref{lem:cut}). The second is that a loop that meets the circle carrying the charge $2\lambda$ can have a negative weight. For $q<3$ this can happen even if the loop encloses neither $x$ nor $y$. We spread this charge over several concentric circles at very different scales. Then a loop has weight at most $0$ only if there is no open circuit in one of the gaps between the circles, and this event has small probability under the tilted measure (Section~\ref{sec:sign}).

\section{Loops, weights and crossing numbers}\label{sec:prelim}

Constants written $C,c_1,\dots$ may depend on $q$, and on nothing else unless we say so. We write $f\asymp g$ if $C^{-1}g\le f\le Cg$.

\subsection{The random-cluster model}\label{subsec:fk}

For $U\subset\R^2$ let $E(U)$ be the set of edges of $\Z^2$ whose midpoints lie in $U$. We use the following facts, which hold for $1\le q\le4$ at the critical point.
\begin{enumerate}
\item[(F1)] The infinite-volume measure $\fk$ is unique, it is invariant under the symmetries of $\Z^2$ and positively associated, and almost surely it has no infinite primal cluster and no infinite dual cluster \cite[Theorems~2 and~3 and p.~10]{DST}.
\item[(F2)] Crossings of rectangles of bounded aspect ratio have probabilities bounded away from $0$ and $1$, uniformly in the scale and in the boundary condition, as long as the distance to the boundary is at least a fixed fraction of the scale. Also, an annulus $\Lambda_{2n}\setminus\Lambda_n$ with free boundary conditions contains an open circuit around the origin with probability at least $c_0>0$ \cite[Theorem~2.1]{DM}.
\item[(F3)] There is polynomial mixing \cite[Proposition~2.9]{DM}. We use it in the following form.
\end{enumerate}

\begin{lemma}\label{lem:mix}
There is an integer $K_0=K_0(q)\ge2$ such that for $x\in\Z^2$, $\rho\ge1$ and $\rho'\ge K_0\rho$, every $f\ge0$ that depends on $E(x+\Lambda_\rho)$ and every $g\ge0$ that depends on $E(\R^2\setminus(x+\Lambda_{\rho'}))$ satisfy
\[
 \tfrac12\,\fk[f]\,\fk[g]\le\fk[fg]\le\tfrac32\,\fk[f]\,\fk[g].
\]
\end{lemma}
\begin{proof}
By translation invariance take $x=0$. For indicators of events that depend on finitely many edges, \cite[Proposition~2.9]{DM} gives the bound in every box $\Lambda_n\supset\Lambda_{\rho'}$ if $K_0$ is large, and we let $n\to\infty$. For a fixed event $\{f=1\}$, the events $\{g=1\}$ for which the bound holds are closed under monotone limits and contain an algebra that generates the edges outside $\Lambda_{\rho'}$. The monotone class theorem gives all such events. Writing $f$ and $g$ as integrals of the indicators of $\{f>u\}$ and $\{g>v\}$, $u,v\ge0$, gives the general case.
\end{proof}

\subsection{Loops}\label{subsec:loops}

The medial lattice has the midpoints of the edges of $\Z^2$ as vertices, and each midpoint is joined to its four nearest midpoints. At the midpoint of an open edge the interfaces turn so as not to cross the edge, and at the midpoint of a closed edge they turn so as not to cross the dual edge. This splits the medial edges into closed curves, the \emph{loops}. All loops are finite almost surely, by (F1). Two loops may touch at a midpoint, but they do not cross each other or themselves. Whether a given closed curve is a loop depends only on the edges whose midpoints lie on it.

For a loop $\ell$ let $\Int\ell$ be the open set of points off $\ell$ about which $\ell$ has non-zero winding number; this number is then $\pm1$. We say that $\ell$ \emph{surrounds} a set $S$ if $S\subset\Int\ell$. Each medial edge has a primal vertex on one side and a dual vertex on the other, at distance $1/2$ from both of its ends. Following a loop, consecutive primal vertices are equal or joined by an open edge. This has two consequences.
\begin{enumerate}
\item[(L1)] A loop does not cross an open path. If $\Gamma$ is an open circuit, every loop stays in the closed inside or in the closed outside of $\Gamma$.
\item[(L2)] If a loop $\ell$ surrounds $B_\rho$ with $\rho>1$, there is an open circuit that surrounds $B_{\rho-1}$ and lies within distance $1$ of $\ell$. Indeed the primal vertices along $\ell$ form a closed walk through open edges. It is homotopic to $\ell$ within distance $1$ of $\ell$, so it winds around $B_{\rho-1}$, and it contains a circuit that does.
\end{enumerate}

\subsection{Charges and loop weights}\label{subsec:weights}

Let $\mu_{x,\rho}$ be the uniform probability measure on the circle $\partial B_\rho(x)$. A \emph{charge distribution} is a finite real combination $\chi=\sum_it_i\mu_{x_i,\rho_i}$ of circle measures. It is \emph{neutral} if $\sum_it_i=0$. The \emph{content} of a loop is $\chi(\Int\ell)$, and for neutral $\chi$ we put
\begin{equation}\label{eq:A}
 A_\chi=\prod_{\ell}c\bigl(\chi(\Int\ell)\bigr).
\end{equation}
A loop that surrounds all the circles, or that neither meets nor surrounds any of them, has content $0$ and weight $1$. So only finitely many factors differ from $1$.

A \emph{loop weight} is a function $w$ that assigns to each closed medial curve a number in $[m,M]$, where $0<m\le1\le M<\infty$, such that $w(\ell)=1$ unless $\ell$ meets some fixed bounded set. Curves with $w(\ell)\ne1$ are \emph{relevant}. Put $\Pi_w=\prod_\ell w(\ell)$, the product being over the loops of the configuration. Then $\Pi_w$ is bounded above and bounded away from $0$, and we define the \emph{tilted measure} and its expectation by
\[
 \tP_w=\frac{\Pi_w\,\fk}{\fk[\Pi_w]},\qquad \tE_w.
\]
If we replace $w$ by $1$ on some set of curves, we get another loop weight with the same $m$ and $M$. We call it a \emph{restriction} of $w$.

\subsection{Crossing numbers}\label{subsec:cross}

For $y\in\R^2$ and $0<\rho<\rho'$ let $A_y(\rho,\rho')=\{\rho\le|z-y|\le\rho'\}$. View loops as parametrized closed curves. A \emph{crossing strand} of an annulus is a maximal arc of a loop that stays in the annulus and meets both boundary circles. Let $X_y^\sigma$ be the number of crossing strands of $A_y(\sigma,2\sigma)$. It is determined by the edges whose midpoints lie within distance $1$ of $A_y(\sigma,2\sigma)$. Since each strand crosses $\partial B_{3\sigma/2}(y)$, there is a deterministic bound
\begin{equation}\label{eq:det}
 X_y^\sigma\le C_0\sigma\qquad(\sigma\ge1).
\end{equation}

\begin{lemma}[Tail of crossing numbers]\label{lem:tail}
There are $\sigma_0\ge10$ and $c_1,C_1>0$ such that for all $y\in\R^2$, $\sigma\ge\sigma_0$ and $k\ge1$, conditionally on all edges whose midpoints are not in $A_y(\sigma+1,2\sigma-1)$,
\[
 \fk[X_y^\sigma\ge k\mid\cdot\,]\le C_1e^{-c_1k\log k}\qquad\text{almost surely}.
\]
\end{lemma}

The proof is in Appendix~\ref{app:cross}. The argument is standard. For $1\le q<4$, \cite[Lemma~2.5]{OAI223a} bounds all exponential moments of such numbers, and for $q=4$ see \cite[Lemma~2.6]{Chen}. The condition concerns only edges outside the annulus in which the strands are counted. The analogous bound for loops near an arbitrary given configuration is false, because the given configuration can contain many long strands that end next to the unexplored region.

Let $w$ be a loop weight and $\sigma\ge\sigma_0$. The pair $(y,\sigma)$ is \emph{good} for $w$ if every relevant curve that meets $B_{2\sigma}(y)$ has diameter at least $30\sigma$. The point of this notion is the following.
\begin{equation}\label{eq:anchor}
\parbox{0.86\textwidth}{\emph{If $(y,\sigma)$ is good for $w$, then at most $X_y^\sigma$ relevant loops meet $B_\sigma(y)$.}}
\end{equation}
Indeed, such a loop leaves $B_{2\sigma}(y)$, so it contains a crossing strand of $A_y(\sigma,2\sigma)$, and different loops contain different strands. A set $\cG$ of good pairs is \emph{descending} if $(y,\sigma)\in\cG$ and $\sigma\ge8\sigma_0$ imply $(z,\sigma/8)\in\cG$ for all $z$ with $|z-y|\le9\sigma$. We use two descending sets.

\begin{enumerate}
\item[(D1)] Let $\cC$ be a finite set of circles such that every relevant curve meets or surrounds a circle in $\cC$. Take $\cG=\{(y,\sigma):\sigma\ge\sigma_0,\ \dist(y,S)\ge32\sigma\text{ for all }S\in\cC\}$.
\item[(D2)] Let $w(\ell)=s$ if $\ell$ surrounds $B_r$ and $\ell\subset B_R$, and $w(\ell)=1$ otherwise. Take $\cG=\{(y,\sigma):\sigma\ge\sigma_0,\ \max(2r,|y|)\ge32\sigma\}$.
\end{enumerate}
To see that the pairs in (D1) are good, let $p\in\ell\cap B_{2\sigma}(y)$ with $\ell$ relevant. Then $\dist(p,S)\ge30\sigma$ for all $S\in\cC$. If $\ell$ meets some $S$, its diameter is at least $30\sigma$. If $\ell$ surrounds $S$, then $p$ is outside the disc bounded by $S$, and the line from $p$ through the centre of $S$ meets $\ell$ again beyond the disc, so the diameter is again at least $30\sigma$. In (D2), a relevant curve through $p$ has diameter at least $\max(2r,|p|)$ by the same argument. Both sets are descending, because moving $y$ by $9\sigma$ leaves distances of at least $23\sigma\ge32\sigma/8$.

\begin{lemma}[Crossing numbers under a tilt]\label{lem:tilt}
Let $Q\ge2$ and $n\ge1$. There is $C=C(n,q,Q)$ such that for every loop weight $w$ with $M/m\le Q$, every descending set $\cG$ of good pairs for $w$ and every $(y,\sigma)\in\cG$,
\[
 \tE_w\bigl[Q^{\,nX_y^\sigma}\bigr]\le C .
\]
\end{lemma}

The proof is in Appendix~\ref{app:cross}. The constant does not depend on the scale or on the weight. For weights that depend only on the number of loops around a point, a related bound is \cite[Lemma~2.6]{OAI223a}. With $w=1$ the lemma says that $X_y^\sigma$ has bounded exponential moments under $\fk$, which also follows from Lemma~\ref{lem:tail}. We mostly use the following consequence.

\begin{lemma}[Removing loops]\label{lem:remove}
Let $w$, $Q$ and $\cG$ be as in Lemma~\ref{lem:tilt}, let $(y_1,\sigma_1),\dots,(y_k,\sigma_k)\in\cG$, and let $\cS$ be a set of closed curves such that every relevant curve in $\cS$ meets $\bigcup_iB_{\sigma_i}(y_i)$. Let $w'$ be the restriction of $w$ that equals $1$ on $\cS$. Then $\fk[\Pi_{w'}]\asymp\fk[\Pi_w]$, with constants that depend only on $q$, $Q$ and $k$.
\end{lemma}
\begin{proof}
Let $V=\sum_iX_{y_i}^{\sigma_i}$. By \eqref{eq:anchor} at most $V$ relevant loops are in $\cS$, so $Q^{-V}\Pi_w\le\Pi_{w'}\le Q^V\Pi_w$. Lemma~\ref{lem:tilt} and H\"older's inequality give $\tE_w[Q^V]\le C$. Hence $\fk[\Pi_{w'}]\le C\,\fk[\Pi_w]$, and by Jensen's inequality $\fk[\Pi_{w'}]\ge\fk[\Pi_w]\,\tE_w[Q^{-V}]\ge C^{-1}\fk[\Pi_w]$.
\end{proof}

\section{Cutting at a scale}\label{sec:cut}

For a loop weight $w$ let $\Pi_{w,\le R}$ be the product of $w(\ell)$ over the loops contained in $B_R$, and let $\Pi_{w,>R}$ be the product over the loops contained in $\R^2\setminus B_R$.

\begin{lemma}[Cut]\label{lem:cut}
Let $w$ be a loop weight with $M/m\le Q$, let $\cG$ be a descending set of good pairs for $w$, and let $\sigma=R/128\ge\sigma_0$. If $(y,\sigma)\in\cG$ for all $y$ with $0.99R\le|y|\le2.01K_0R$, then
\[
 \fk[\Pi_w]\asymp\fk[\Pi_{w,\le R}]\;\fk[\Pi_{w,>2K_0R}],
\]
with constants that depend only on $q$ and $Q$.
\end{lemma}
\begin{proof}
A loop that is contained neither in $B_R$ nor in $\R^2\setminus B_{2K_0R}$ passes through a point $p$ with $R\le|p|\le2K_0R$. The point $y$ of $\sigma\Z^2$ nearest to $p$ satisfies $|p-y|<\sigma$ and $0.99R\le|y|\le2.01K_0R$. There are at most $CK_0^2$ such points $y$, so Lemma~\ref{lem:remove} gives $\fk[\Pi_w]\asymp\fk[\Pi_{w,\le R}\Pi_{w,>2K_0R}]$. The first factor depends on $E(\Lambda_R)$. The second depends on edges with midpoints outside $B_{2K_0R}\supset\Lambda_{K_0R}$. Apply Lemma~\ref{lem:mix}.
\end{proof}

Let $I=(-\frac\pi2-\lambda,\frac\pi2-\lambda)$, the interval around $-\lambda$ on which $c(t)>0$. For $t\in I$ and $1\le r\le R$ put
\[
 \alpha_t(r,R)=\E\bigl[c(t)^{N(r,R)}\bigr],\qquad
 L_t(r,R)=\E\Bigl[\prod_{\ell\subset B_R}c\bigl(t\,\mu_{0,r}(\Int\ell)\bigr)\Bigr].
\]
The factors in $L_t$ are positive, because $tf\in I$ for $f\in[0,1]$. In Propositions~\ref{prop:one} and~\ref{prop:ratio} the constants may depend on $t$.

\begin{proposition}\label{prop:one}
Let $t\in I$.
\begin{enumerate}
\item[(a)] For each $k\ge1$ there is $C(k)$ with $C(k)^{-1}\le\alpha_t(r,R)\le C(k)$ for $1\le r\le R\le kr$.
\item[(b)] $\alpha_t(r,S)\asymp\alpha_t(r,R)\,\alpha_t(R,S)$ for $1\le r\le R\le S$.
\item[(c)] $L_t(r,R')\asymp L_t(r,R)\,\alpha_t(R,R')$ for $r\ge1$ and $4r\le R\le R'$.
\item[(d)] $|\log\alpha_t(r,R)|\le C(1+\log(R/r))$ for $1\le r\le R$.
\end{enumerate}
\end{proposition}
\begin{proof}
Let $s=c(t)$ and $Q\ge4$ with $Q^{-1/2}\le s\le Q^{1/2}$. Since $c$ is concave on $I$ and $c\le1/\cos\lambda\le2$, we have $\min(1,s)\le c(tf)\le2$ for $f\in[0,1]$. So $M/m\le2Q^{1/2}\le Q$ for all weights used below.

(a) If $r<8\sigma_0$, then $N(r,R)$ is bounded, since every counted loop uses a medial edge in $B_R$. Let $r\ge8\sigma_0$ and $\sigma=r/8$. A loop counted by $N(r,R)$ has diameter at least $16\sigma$ and passes within distance $\sigma$ of a point $y\in\sigma\Z^2$ with $|y|\le2kr$, so it contains a crossing strand of $A_y(\sigma,2\sigma)$. Hence $N(r,R)\le V$ for a sum $V$ of $C(k)$ crossing numbers. By Lemma~\ref{lem:tail} and H\"older's inequality $\E[Q^V]\le C(k)$. So $\alpha_t(r,R)\le C(k)$ and $\alpha_t(r,R)\ge\E[Q^{-V}]\ge C(k)^{-1}$.

(b) First let $R\ge128\sigma_0$. Use the weight and the set (D2) for $(r,S)$. For $\sigma=R/128$ and $|y|\ge0.99R$ we have $|y|\ge32\sigma$. If $S\ge2K_0R$, Lemma~\ref{lem:cut} applies. A loop outside $B_{2K_0R}$ that surrounds $B_r$ surrounds $B_{2K_0R}$. Hence $\alpha_t(r,S)\asymp\alpha_t(r,R)\,\alpha_t(2K_0R,S)$. The same with $r=R$ gives $\alpha_t(R,S)\asymp\alpha_t(2K_0R,S)$, because no loop surrounds $B_R$ and stays in it. This proves (b). If $S<2K_0R$, the loops counted by $N(r,S)$ and not by $N(r,R)$ meet $\{R\le|z|\le2K_0R\}$, so Lemma~\ref{lem:remove} gives $\alpha_t(r,S)\asymp\alpha_t(r,R)$, and $\alpha_t(R,S)\asymp1$ by (a). Now let $R<128\sigma_0$. Every loop counted by $N(r,S)$ and not by $N(R,S)$ meets $B_R$, so $0\le N(r,S)-N(R,S)\le C$, and $N(r,R)\le C$. Again (b) follows.

(c) Let $w(\ell)=c(t\mu_{0,r}(\Int\ell))$ for $\ell\subset B_{R'}$ and $w(\ell)=1$ otherwise. Use (D1) with the single circle $\partial B_r$. If $R\ge128\sigma_0$, $\sigma=R/128$ and $|y|\ge0.99R$, then $\dist(y,\partial B_r)\ge0.99R-R/4\ge32\sigma$. So Lemma~\ref{lem:cut} applies. The first factor is $L_t(r,R)$. A relevant loop outside $B_{2K_0R}$ surrounds $B_{2K_0R}$ and has weight $c(t)$, so the second factor is $\alpha_t(2K_0R,R')\asymp\alpha_t(R,R')$, by (a) and (b); if $R'<2K_0R$ it is $1$, and $\alpha_t(R,R')\asymp1$. If $R<128\sigma_0$, all but a bounded number of the relevant loops surround $B_R$. Then $L_t(r,R)\asymp1$ and $L_t(r,R')\asymp\alpha_t(R,R')$.

(d) Use (a) with $k=2$ and (b) for successive doublings.
\end{proof}

\section{Charges and the height function}\label{sec:gauss}

For neutral charge distributions let
\[
 \cE(\chi)=-\frac1{2\pi}\iint\log|x-y|\;\chi(\dd x)\,\chi(\dd y),\qquad \sigma_q^2=\frac2{\pi-\lambda}=4\pi a.
\]
For $T\in\N$ let $\chi^T$ be the image of $\chi$ under $x\mapsto Tx$. If $\chi=\sum_it_i\mu_{x_i,\rho_i}$, then $\chi^T=\sum_it_i\mu_{Tx_i,T\rho_i}$.

\begin{proposition}\label{prop:electric}
Let $1\le q<4$ and let $\chi$ be a neutral charge distribution. Then
\[
 \lim_{T\to\infty}\fk[A_{\chi^T}]=\exp\bigl(-\tfrac12\sigma_q^2\,\cE(\chi)\bigr).
\]
\end{proposition}

The proof is in Appendix~\ref{app:electric}. It combines the Baxter--Kelland--Wu coupling with the Gaussian limit \cite[Theorem~1.1(1)]{OAI225}. A related statement, for a larger class of test functions, is printed in \cite[Corollary~3.2]{DKLM}. We do not use it, because its proof there relies on work in preparation by other authors.

The logarithmic potential $-\frac1{2\pi}\int\log|z-y|\,\mu_{x,\rho}(\dd y)$ equals $-\frac1{2\pi}\log\max(|z-x|,\rho)$. So circles that bound disjoint discs interact like point charges at their centres. A circle of radius $W$ interacts with everything inside it through $-\frac1{2\pi}\log W$.

\paragraph{The configuration.} Fix $t\in I$ and put $\bar t=-2\lambda-t$, which is also in $I$. Let
\begin{equation}\label{eq:params}
 n_\lambda=\Bigl\lfloor\frac{2\lambda}{\pi/2-\lambda}\Bigr\rfloor+1,\qquad d_0=64K_0,\qquad W_0=8K_0\rho d_0,\qquad W_j=K^jW_0\quad(1\le j\le n_\lambda).
\end{equation}
Here $\rho\ge2$ is an integer that we shall send to infinity at the end, and $K\ge32K_0$ is an integer that depends only on $q$ and $t$ and is chosen in Section~\ref{sec:sign}. For $d\in\{d_0,\rho d_0\}$ let $x_d=(-\frac d2,0)$, $y_d=(\frac d2,0)$ and
\begin{equation}\label{eq:chi}
 \chi_d=t\,\mu_{x_d,1}+\bar t\,\mu_{y_d,1}+\frac{2\lambda}{n_\lambda}\sum_{j=1}^{n_\lambda}\mu_{0,W_j}.
\end{equation}
This is neutral. All the centres of $\chi_d^T$ are in $\Z^2$, because $d_0$ is even. In $\cE(\chi_d)$ only the interaction of the two unit circles depends on $d$. It contributes $2t\bar t\cdot(-\frac1{2\pi}\log d)=\frac{t(t+2\lambda)}\pi\log d$. By Proposition~\ref{prop:electric} and $\sigma_q^2=4\pi a$,
\begin{equation}\label{eq:ratio}
 \lim_{T\to\infty}\frac{\fk[A_{\chi_{\rho d_0}^T}]}{\fk[A_{\chi_{d_0}^T}]}=\rho^{-2g(t)},\qquad g(t)=a(t^2+2\lambda t).
\end{equation}

\section{Sign control and the proof of Theorem~\ref{thm:main}}\label{sec:sign}

\begin{proposition}\label{prop:ratio}
Let $t\in I$. One can choose $K=K(q,t)$ in \eqref{eq:params} such that for some $C=C(q,t)$, every integer $\rho\ge2$ and all $T\ge T_0(q,t)$,
\[
 \Bigl|\log\frac{\fk[A_{\chi_{\rho d_0}^T}]}{\fk[A_{\chi_{d_0}^T}]}-2\log\alpha_t(d_0T,\rho d_0T)\Bigr|\le C .
\]
\end{proposition}

The expectations in the ratio are positive; this is part of the proof. We fix $\rho$, $T$ and $d\in\{d_0,\rho d_0\}$ and write $\chi=\chi_d^T$ and $A=A_\chi$. Constants do not depend on $\rho$, $T$, $d$, and they do not depend on $K$ until $K$ is fixed.

\subsection{A positive weight}

Let $m_0>0$ be the minimum of $c$ over the compact set $[\min(t,\bar t,-2\lambda),\max(t,\bar t,0)]\cup[0,2\lambda/n_\lambda]$. It is positive because $t,\bar t,0,-2\lambda\in I$ and $2\lambda/n_\lambda<\pi/2-\lambda$, and $m_0\le c(0)=1$. Let
\[
 w^+(\ell)=\max\bigl(|c(\chi(\Int\ell))|,m_0\bigr)\in[m_0,1/\cos\lambda],\qquad \Pi^+=\Pi_{w^+} .
\]
This is a loop weight, and we take $Q=\max(2,1/(m_0\cos\lambda))$. A relevant curve has non-zero content, so it meets or surrounds one of the $n_\lambda+2$ circles, and (D1) applies with these circles. Always $|A|\le\Pi^+$.

Let $g_j=\{2W_{j-1}T\le|z|\le W_jT/2\}$ for $1\le j\le n_\lambda$, and let $G$ be the event that each $g_j$ contains an open circuit around $0$.

\begin{lemma}\label{lem:G}
On $G$ we have $A=\Pi^+$.
\end{lemma}
\begin{proof}
Let $\Gamma_j\subset g_j$ be open circuits around $0$. By (L1) each loop stays inside $\Gamma_1$, or between $\Gamma_j$ and $\Gamma_{j+1}$ for some $1\le j<n_\lambda$, or outside $\Gamma_{n_\lambda}$. A loop inside $\Gamma_1$ has content $tf_1+\bar tf_2$ with $f_1,f_2\in[0,1]$, which lies in $[\min(t,\bar t,-2\lambda),\max(t,\bar t,0)]$, since $t+\bar t=-2\lambda$. A loop in one of the other regions can meet only the circle $\partial B_{W_jT}$. It does not cross $\Gamma_j$, so it surrounds either all the circles inside $\Gamma_j$ or none of them. In the first case its content is $-2\lambda+\frac{2\lambda}{n_\lambda}(j-1+f)$ with $f\in[0,1]$, which lies in $[-2\lambda,0]$. In the second case its content is $\frac{2\lambda}{n_\lambda}f\in[0,\frac{2\lambda}{n_\lambda}]$. In all cases $c(\chi(\Int\ell))\ge m_0$.
\end{proof}

\begin{lemma}\label{lem:Gc}
There are $C,c>0$ that depend only on $q$ and $t$ such that $\tP_{w^+}[G^c]\le CK^{-c}$ for every integer $K\ge32K_0$ and all $T\ge T_0(q,t)$.
\end{lemma}
\begin{proof}
Fix $j$ and let $H$ be the event that $g_j$ contains no open circuit around $0$. Put $\rho_1=4W_{j-1}T$ and $\rho_2=W_jT/(8K_0)$, so $\rho_2/\rho_1=K/(32K_0)\ge1$ and $g_j=\{\rho_1/2\le|z|\le4K_0\rho_2\}$. The circles inside $B_{W_{j-1}T}$ lie in $B_{\rho_1/4}$, also when $j=1$, because then they are the two circles of radius $T$, which lie in $B_{\rho d_0T}$. All other circles lie outside $B_{8K_0\rho_2-1}$. Therefore the hypothesis of Lemma~\ref{lem:cut} holds for $w^+$, and for each of its restrictions, at both scales $R=\rho_1$ and $R=\rho_2$: for $0.99R\le|y|\le2.01K_0R$ the distance from $y$ to every circle is at least $0.99R-R/4\ge32R/128$.

\emph{Upper bound for $\fk[\Pi^+\1_H]$.} We may assume $K\ge400K_0^4$, since otherwise the claim is trivial. Consider a relevant loop that is contained in neither $B_{\rho_1}$ nor $\R^2\setminus B_{2K_0\rho_2}$. Either it meets one of the annuli $\{\rho_i\le|z|\le2K_0\rho_i\}$, $i=1,2$, or it is contained in $\{2K_0\rho_1<|z|<\rho_2\}$. In the second case it meets no circle. Being relevant, it surrounds one, hence it surrounds $B_{2K_0\rho_1}$. By (L2) there is then an open circuit around $0$ in $\{2K_0\rho_1-1\le|z|\le\rho_2+1\}\subset g_j$, and $H$ fails. So, as in the proof of Lemma~\ref{lem:cut}, on $H$
\[
 \Pi^+\le F_1F_3,\qquad F_1=\Pi_{w^+,\le\rho_1}\,Q^{V_1},\qquad F_3=Q^{V_2}\,\Pi_{w^+,>2K_0\rho_2},
\]
where $V_i$ is the sum of the crossing numbers $X_y^{\sigma_i}$, $\sigma_i=\rho_i/128$, over $y\in\sigma_i\Z^2$ with $0.99\rho_i\le|y|\le2.01K_0\rho_i$. For large $T$, $F_1$ depends on $E(\Lambda_{2.05K_0\rho_1})$ and $F_3$ on edges with midpoints outside $\Lambda_{0.6\rho_2}$. Let
\[
 D=\Lambda_{\rho_2/(2K_0)}\setminus\Lambda_{3K_0^2\rho_1}\subset g_j ,
\]
and let $H'\supset H$ be the event that $D$ contains no open circuit around $0$. The ratio of the radii of $D$ is $K/(192K_0^4)\ge2$. By (F2), applied successively in disjoint dyadic annuli with free boundary conditions, $\fk[H']\le CK^{-c}$. Since $3K_0^2\rho_1\ge K_0\cdot2.05K_0\rho_1$ and $0.6\rho_2\ge K_0\cdot\rho_2/(2K_0)$, Lemma~\ref{lem:mix} applies twice and gives
\[
 \fk[\Pi^+\1_H]\le\fk[F_1\1_{H'}F_3]\le\tfrac94\,\fk[F_1]\,\fk[H']\,\fk[F_3].
\]
Lemma~\ref{lem:tilt} for the restrictions of $w^+$ to curves in $B_{\rho_1}$ and to curves outside $B_{2K_0\rho_2}$ gives $\fk[F_1]\le C\fk[\Pi_{w^+,\le\rho_1}]$ and $\fk[F_3]\le C\fk[\Pi_{w^+,>2K_0\rho_2}]$. Hence
\begin{equation}\label{eq:Hup}
 \fk[\Pi^+\1_H]\le CK^{-c}\,\fk[\Pi_{w^+,\le\rho_1}]\;\fk[\Pi_{w^+,>2K_0\rho_2}].
\end{equation}

\emph{Lower bound for $\fk[\Pi^+]$.} Apply Lemma~\ref{lem:cut} to $w^+$ at $R=\rho_1$, and then to the restriction of $w^+$ to curves outside $B_{2K_0\rho_1}$ at $R=\rho_2$. This gives
\[
 \fk[\Pi^+]\asymp\fk[\Pi_{w^+,\le\rho_1}]\;\fk[\Pi_{\mathrm{mid}}]\;\fk[\Pi_{w^+,>2K_0\rho_2}],
\]
where $\Pi_{\mathrm{mid}}$ is the product over the loops contained in $B_{\rho_2}\setminus B_{2K_0\rho_1}$. By the argument above a relevant loop there has content $-2\lambda+\frac{2\lambda}{n_\lambda}(j-1)\in[-2\lambda,0]$, and $c\ge1$ on $[-2\lambda,0]$. So $\Pi_{\mathrm{mid}}\ge1$. Together with \eqref{eq:Hup} this gives $\tP_{w^+}[H]\le CK^{-c}$. Sum over $j\le n_\lambda$.
\end{proof}

Now fix an integer $K=K(q,t)\ge32K_0$ such that the bound of Lemma~\ref{lem:Gc} is at most $\frac14$. By Lemma~\ref{lem:G} and $|A|\le\Pi^+$ we have $|\fk[A]-\fk[\Pi^+]|\le2\fk[\Pi^+\1_{G^c}]\le\frac12\fk[\Pi^+]$. So
\begin{equation}\label{eq:APi}
 \tfrac12\,\fk[\Pi^+]\le\fk[A]\le\tfrac32\,\fk[\Pi^+].
\end{equation}

\subsection{Separating the two points}

\begin{proof}[Proof of Proposition~\ref{prop:ratio}]
Let $R=4\rho d_0T$. The two circles of radius $T$ lie in $B_{R/4}$, and $W_1T=2KK_0R$. As before, Lemma~\ref{lem:cut} applies to $w^+$ at the scale $R$ and gives
\begin{equation}\label{eq:far}
 \fk[\Pi^+]\asymp\fk[\Pi_{w^+,\le R}]\;\fk[\Pi_{w^+,>2K_0R}].
\end{equation}
A loop outside $B_{2K_0R}$ surrounds both small circles or neither, so the second factor is the same for $d=d_0$ and $d=\rho d_0$.

Now consider the first factor. Write $x=Tx_d$, $y=Ty_d$, so $|x-y|=dT$, and let $R'=dT/(8K_0)\ge8T$. Loops in $B_R$ see only the two small circles, and their weight is $c$ of their content. We claim that every relevant loop in $B_R$ that is contained neither in $B_{R'}(x)$ nor in $B_{R'}(y)$ passes through a point $p$ with $|p|\le dT$ whose distance to both small circles is at least $3R'/8$.
\begin{itemize}
\item Suppose the loop meets $B_{R'/2}(x)$. Since it leaves $B_{R'}(x)$, it passes through a point $p$ with $|p-x|=R'/2$. Its distance to $\partial B_T(x)$ is $R'/2-T\ge3R'/8$, and its distance to $\partial B_T(y)$ is larger. The same argument applies to $y$.
\item Suppose the loop meets neither $B_{R'/2}(x)$ nor $B_{R'/2}(y)$. Then it meets no small circle. If it surrounds both small circles its weight is $c(-2\lambda)=1$, and if it surrounds none its weight is $c(0)=1$. So a relevant loop surrounds exactly one of $x$ and $y$, and it crosses the segment from $x$ to $y$ at a point $p$. Again the distance of $p$ to the small circles is at least $R'/2-T$.
\end{itemize}
Let $\sigma=R'/128=dT/(1024K_0)$, which is at least $\sigma_0$ for large $T$. The point $z\in\sigma\Z^2$ nearest to $p$ is within distance $\sigma$ of $p$, and its distance to the small circles is at least $48\sigma-\sigma\ge32\sigma$. The number of such $z$ is bounded by a constant that depends only on $K_0$. By Lemma~\ref{lem:remove},
\[
 \fk[\Pi_{w^+,\le R}]\asymp\fk[\Pi_x\Pi_y],
\]
where $\Pi_x$ is the product over the loops in $B_{R'}(x)$, and $\Pi_y$ that over the loops in $B_{R'}(y)$. The first depends on $E(x+\Lambda_{R'})$. The second depends on edges with midpoints outside $x+\Lambda_{K_0R'}$, since $|x-y|=8K_0R'$ and the segment from $x$ to $y$ is horizontal. By Lemma~\ref{lem:mix} and translation invariance, and then by parts (a) and (c) of Proposition~\ref{prop:one} with $dT=8K_0R'$,
\[
 \fk[\Pi_{w^+,\le R}]\asymp L_t(T,R')\,L_{\bar t}(T,R')\asymp L_t(T,dT)\,L_{\bar t}(T,dT).
\]
Take the ratio of these quantities for $d=\rho d_0$ and $d=d_0$, and use \eqref{eq:APi}, \eqref{eq:far} and part (c) of Proposition~\ref{prop:one}:
\[
 \frac{\fk[A_{\chi_{\rho d_0}^T}]}{\fk[A_{\chi_{d_0}^T}]}\asymp\alpha_t(d_0T,\rho d_0T)\;\alpha_{\bar t}(d_0T,\rho d_0T)=\alpha_t(d_0T,\rho d_0T)^2 .
\]
The last equality holds because $c(\bar t)=c(t)$. The constants depend only on $q$ and $t$.
\end{proof}

We never estimated $L_t(T,d_0T)$, which collects the loops that cross a charged circle at small scales. It cancels in the ratio.

\subsection{From fixed ratios to exponents}

\begin{lemma}\label{lem:fixed}
Let $\alpha(r,R)>0$ be defined for $1\le r\le R$, with $\alpha(r,S)\asymp\alpha(r,R)\alpha(R,S)$ and $|\log\alpha(r,R)|\le C(1+\log(R/r))$. Suppose there are $d_0\in\N$, $g\in\R$ and $C'$ such that for every integer $\rho\ge2$
\[
 \limsup_{T\to\infty,\ T\in\N}\bigl|\log\alpha(d_0T,\rho d_0T)+g\log\rho\bigr|\le C'.
\]
Then $\log\alpha(r,R)/\log(R/r)\to-g$ as $R/r\to\infty$, uniformly in $r\ge1$.
\end{lemma}
\begin{proof}
All constants $C_i$ below are independent of $\rho$. Let $R'\ge d_0$ be real, $T=\lfloor R'/d_0\rfloor$ and $R=d_0T$, so that $R\le R'<2R$. Two applications of the product relation to $\alpha(R,\rho R')$ give
\[
 \log\alpha(R',\rho R')=\log\alpha(R,\rho R)+\log\alpha(\rho R,\rho R')-\log\alpha(R,R')+O(1),
\]
and the last two logarithms are bounded. So there is $R_0(\rho)$ with $|\log\alpha(R',\rho R')+g\log\rho|\le C_2$ for all real $R'\ge R_0(\rho)$.

Let $R/r=\rho^ns$ with $1\le s<\rho$. By the product relation, $\log\alpha(r,R)$ differs from $\sum_{i<n}\log\alpha(\rho^ir,\rho^{i+1}r)+\log\alpha(\rho^nr,R)$ by at most $C_3n$. At most $n_0(\rho)$ of the scales $\rho^ir$ are below $R_0(\rho)$. The corresponding terms and the last term are at most $C(1+\log\rho)$ in absolute value. Therefore
\[
 \bigl|\log\alpha(r,R)+gn\log\rho\bigr|\le(C_2+C_3)n+(n_0(\rho)+1)(C+|g|)(1+\log\rho).
\]
Divide by $\log(R/r)\in[n\log\rho,(n+1)\log\rho)$ and let $R/r\to\infty$: the limsup of $|\log\alpha(r,R)/\log(R/r)+g|$, uniformly in $r$, is at most $(C_2+C_3)/\log\rho$. Let $\rho\to\infty$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Given $0<s\le2/\sqrt q=1/\cos\lambda$, let $t=u(s)-\lambda\in[-\lambda,\frac\pi2-\lambda)\subset I$. Then $c(t)=s$ and $g(t)=a((t+\lambda)^2-\lambda^2)=\gamma(s)$. By \eqref{eq:ratio} and Proposition~\ref{prop:ratio}, for each integer $\rho\ge2$
\[
 \limsup_{T\to\infty}\bigl|2\log\alpha_t(d_0T,\rho d_0T)+2g(t)\log\rho\bigr|\le C(q,t).
\]
Apply Lemma~\ref{lem:fixed} with Proposition~\ref{prop:one}(b) and (d).
\end{proof}

\section{The mean and the large deviations}\label{sec:ld}

For $1\le r<R$ and $\theta\in\R$ let $f_{r,R}(\theta)=\log\E[e^{\theta N(r,R)}]/\log(R/r)$. This is finite, convex and differentiable, because $N(r,R)$ is bounded. By Theorem~\ref{thm:main}, for each $\theta\le\theta_{\max}$, uniformly in $r\ge1$,
\begin{equation}\label{eq:f}
 f_{r,R}(\theta)\longrightarrow\Lambda(\theta)=a(\lambda^2-u^2),\qquad \cos u=e^\theta\cos\lambda,\quad u\in[0,\tfrac\pi2).
\end{equation}
Here $\frac{\dd u}{\dd\theta}=-\cot u$ for $\theta<\theta_{\max}$, so
\begin{equation}\label{eq:Lp}
 \Lambda'(\theta)=2a\,u\cot u .
\end{equation}
Since $u\cot u$ decreases from $1$ to $0$ on $(0,\frac\pi2)$, $\Lambda'$ is a strictly increasing bijection from $(-\infty,\theta_{\max})$ to $(0,2a)$, where $2a=\kappa/(4\pi^2)$.

\begin{proof}[Proof of Corollary~\ref{cor:mean}]
We have $f_{r,R}(0)=0$ and $f_{r,R}'(0)=\E[N(r,R)]/\log(R/r)$. By convexity, for $0<h<\theta_{\max}$,
\[
 -\frac{f_{r,R}(-h)}h\le\frac{\E[N(r,R)]}{\log(R/r)}\le\frac{f_{r,R}(h)}h .
\]
Let $R/r\to\infty$ and then $h\downarrow0$. The limit is $\Lambda'(0)=2a\lambda\cot\lambda=\nu$. For $q=1$ we have $\lambda=\pi/3$ and $\kappa=6$, so $\nu=\frac{6\cdot\pi/3}{4\pi^2\sqrt3}=\frac1{2\sqrt3\,\pi}$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:ld}]
This is the G\"artner--Ellis argument on the range where the limit is known. Write $f_n=f_{r_n,R_n}$, so $\E[e^{\theta\ell_nX_n}]=e^{\ell_nf_n(\theta)}$.

\emph{The function $J$.} It is a supremum of affine functions, hence convex and lower semicontinuous, and $J\ge0$ by taking $\theta=0$. Since $\Lambda$ is convex with $\Lambda(0)=0$ and $\Lambda'(0)=\nu$, we have $\Lambda(\theta)\ge\theta\nu$, so $J(\nu)=0$, and for $x\ge\nu$ (respectively $x\le\nu$) the supremum may be taken over $\theta\ge0$ (respectively $\theta\le0$). If $x\ne\nu$, small $\theta$ of the sign of $x-\nu$ give $J(x)>0$. So $J$ is non-increasing on $(-\infty,\nu]$ and non-decreasing on $[\nu,\infty)$. As $\theta\to-\infty$, $\Lambda(\theta)\to a(\lambda^2-\frac{\pi^2}4)$, so $J=\infty$ on $(-\infty,0)$. For $0<x<2a$ the supremum is attained where $\Lambda'(\theta)=x$, that is, at $\theta=\log(\cos u/\cos\lambda)$ with $x=2a\,u\cot u$. This gives \eqref{eq:J}.

\emph{Upper bound.} If $\nu\in F$ there is nothing to prove. Otherwise let $x_+=\inf(F\cap[\nu,\infty))$ and $x_-=\sup(F\cap(-\infty,\nu])$, where these sets are non-empty. By Chebyshev's inequality, for $0\le\theta\le\theta_{\max}$,
\[
 \ell_n^{-1}\log\fk[X_n\ge x_+]\le-\theta x_++f_n(\theta)\longrightarrow-(\theta x_+-\Lambda(\theta)),
\]
and the infimum over these $\theta$ is $-J(x_+)$. The same with $\theta\le0$ bounds $\fk[X_n\le x_-]$ by $-J(x_-)$ on this scale, also when $J(x_-)=\infty$. By monotonicity $\inf_FJ=\min(J(x_-),J(x_+))$.

\emph{Lower bound.} Let $x\in G$ with $0<x<2a$, let $\theta_x<\theta_{\max}$ solve $\Lambda'(\theta_x)=x$, and let $\Prob_n$ be the measure with density $e^{\theta_x\ell_nX_n-\ell_nf_n(\theta_x)}$ with respect to $\fk$. For small $|h|$ the normalized logarithmic moment generating function of $X_n$ under $\Prob_n$ at $h$ is $f_n(\theta_x+h)-f_n(\theta_x)\to\Lambda(\theta_x+h)-\Lambda(\theta_x)=xh+o(h)$. By Chebyshev's inequality $\Prob_n[|X_n-x|\ge\varepsilon]\to0$ for each $\varepsilon>0$. If $(x-\varepsilon,x+\varepsilon)\subset G$, then
\[
 \fk[X_n\in G]\ge e^{\ell_n(f_n(\theta_x)-\theta_xx-|\theta_x|\varepsilon)}\,\Prob_n[|X_n-x|<\varepsilon].
\]
So the liminf in \eqref{eq:ldl} is at least $-J(x)-|\theta_x|\varepsilon$. Let $\varepsilon\downarrow0$ and take the supremum over $x$.
\end{proof}

\section{The one-arm exponent}\label{sec:arm}

As $s\downarrow0$ the weight $s^N$ decreases to the indicator of $\{N=0\}$, and $\gamma(s)$ increases to
\begin{equation}\label{eq:xi}
 \gamma(0+)=a\Bigl(\frac{\pi^2}4-\lambda^2\Bigr)=\frac{\kappa}{8\pi^2}\cdot\frac{\pi(8-\kappa)}{2\kappa}\cdot\frac{\pi(3\kappa-8)}{2\kappa}=\frac{(8-\kappa)(3\kappa-8)}{32\kappa}=\xi_1 ,
\end{equation}
where we used $\lambda=\pi(\kappa-4)/\kappa$. An open path from $\Lambda_r$ to $\partial\Lambda_R$ excludes loops between them, so $\pi_1$ is bounded above by $\fk[N=0]$ for a suitable count $N$. The converse comparison is from our earlier paper. For integers $1\le r<R$ let $N_\square(r,R)$ be the number of loops that surround $\Lambda_r$ and are contained in $\Lambda_R$.

\begin{theorem}[{\cite[Theorem~1 and Corollary~2]{PeiFew}}]\label{thm:few}
Let $1\le q\le4$.
\begin{enumerate}
\item[(i)] There is $C=C(q)\ge1$ such that for all integers $1\le r<R$ and $0\le s<1/C$, with $m=\lfloor\log_2(R/r)\rfloor$,
\[
 \pi_1(r,R)\le\E\bigl[s^{N_\square(r,R)}\bigr]\le C(1-Cs)^{-m-1}\,\pi_1(r,R).
\]
\item[(ii)] Let $s_k\downarrow0$, and suppose that for each $k$ there is $g_k$ such that $\E[s_k^{N_\square(r,R)}]=(r/R)^{g_k+o(1)}$ as $R/r\to\infty$, uniformly in $r\ge1$. Then $\pi_1(r,R)=(r/R)^{\xi+o(1)}$ with the same uniformity, where $\xi=\lim_kg_k$, and $\fk[0\leftrightarrow\partial\Lambda_n]=n^{-\xi+o(1)}$.
\end{enumerate}
\end{theorem}

Part (i) is a finite-scale estimate. It bounds the probability that exactly $k$ loops surround $\Lambda_r$ in $\Lambda_R$ by $\binom{m+k}kC^{k+1}\pi_1(r,R)$: the binomial coefficient counts the scales at which the loops come closest to $\Lambda_r$, and between these scales there are primal or dual arms. Part (ii) follows by letting $R/r\to\infty$ for each $s_k$ separately, because $\log(1-Cs_k)^{-1}\to0$.

\begin{proof}[Proof of Theorem~\ref{thm:arm}]
Fix $0<s<1$. A loop that surrounds $B_{\sqrt2r}$ surrounds $\Lambda_r$, and a loop in $B_R$ is in $\Lambda_R$. A loop that surrounds $\Lambda_r$ surrounds $B_r$, and a loop in $\Lambda_R$ is in $B_{\sqrt2R}$. Hence $N(\sqrt2r,R)\le N_\square(r,R)\le N(r,\sqrt2R)$ and
\[
 \E\bigl[s^{N(r,\sqrt2R)}\bigr]\le\E\bigl[s^{N_\square(r,R)}\bigr]\le\E\bigl[s^{N(\sqrt2r,R)}\bigr].
\]
By Theorem~\ref{thm:main} both outer terms are $(r/R)^{\gamma(s)+o(1)}$, uniformly in $r\ge1$. So the hypothesis of Theorem~\ref{thm:few}(ii) holds for every sequence $s_k\downarrow0$ in $(0,1)$ with $g_k=\gamma(s_k)$, and $\gamma(s_k)\to\xi_1$ by \eqref{eq:xi}.
\end{proof}

\section*{AI assistance}
AI tools were used to develop the proofs, search the literature, check the cited preprints as described in Appendix~\ref{app:input}, run numerical checks of the identities, carry out separate informal checks of the arguments and draft the manuscript. These checks do not constitute peer review or formal verification.

\appendix
\section{Crossing numbers: proofs}\label{app:cross}

\subsection{Tail of crossing numbers}

For $y\in\Z^2$ and integers $s\ge s_*$ let $D=D_y(s)$ be the closed box annulus between $y+\partial\Lambda_s$ and $y+\partial\Lambda_{2s}$. Here $s_*\ge1$ is a constant that depends only on $q$. Let $K(D)$ be the number of clusters of the configuration restricted to $E(D)$ that come within distance $1$ of both boundary components of $D$.

\begin{lemma}\label{lem:clusters}
There is $c_2=c_2(q)\in(0,1)$ such that, conditionally on all edges outside $E(D)$, $\fk[K(D)\ge n\mid\cdot\,]\le(1-c_2)^n$ almost surely, for all $n\ge0$.
\end{lemma}
\begin{proof}
Explore the restricted clusters that come within distance $1$ of the inner boundary one after the other, each with the closed edges next to it, until $n$ of them have reached the outer boundary. By the domain Markov property, the law of the unexplored edges of $E(D)$ is then a random-cluster measure in which only vertices near $\partial D$ are wired to each other. By comparison of boundary conditions it is dominated by the restriction of the measure on $E(D)$ with fully wired boundary, conditioned on the explored edges being closed, and hence by the restriction of the wired measure itself. An additional crossing cluster is excluded if there is a dual circuit around $D$ at distance more than $1$ from $\partial D$. Under the wired measure this has probability at least $c_2>0$, by (F2) for the dual model in four rectangles and positive association. So each further crossing cluster has conditional probability at most $1-c_2$.
\end{proof}

\begin{lemma}\label{lem:arcs}
If the loops contain $n$ disjoint arcs, each of which stays in $D$ and joins its two boundary components, then $K(D)\ge n/2$.
\end{lemma}
\begin{proof}
Let $n\ge1$. We may take all such arcs, in cyclic order around $D$. The primal vertices along an arc are joined by open edges whose midpoints are on the arc, so they belong to one crossing cluster of the restricted configuration. In the same way there is a dual crossing cluster on the other side of the arc. Between two consecutive arcs the two adjacent sides are both primal or both dual, because a primal and a dual crossing are separated by a crossing arc of a loop. So primal and dual sectors alternate, $n$ is even, there are $n/2$ primal sectors, and different primal sectors contain different clusters, because dual crossings separate them.
\end{proof}

\begin{proof}[Proof of Lemma~\ref{lem:tail}]
We write $c,C$ for constants that depend only on $q$, and we may assume that $k$ is large and, by \eqref{eq:det}, that $k\le C_0\sigma$. Let $\mathsf B\ge C_0s_*$ be a constant to be chosen, and put $m=k/\mathsf B\le\sigma/s_*$. Let $h$ be the largest integer with $2^h(h+1)\le m/1000$. For large $k$ we have $h\ge\frac12\log_2m\ge1$. For $1\le j\le h$ consider the circle about $y$ of radius
\[
 \rho_j=\sigma\Bigl(1.2+\frac{0.6\,j}{h+1}\Bigr)
\]
and divide it into $m_j=\lfloor m2^{-j}\rfloor$ arcs $I$ of equal length $\ell_j$. Since $m2^{-j}\ge2$, we have $7\cdot2^j\sigma/m\le\ell_j\le23\cdot2^j\sigma/m$, and in particular $\ell_j\ge14s_*$. To each arc $I$ attach the box annulus $D_I=D_{y_I}(\lceil\ell_j\rceil)$, where $y_I$ is a lattice point nearest to the midpoint of $I$. The arc $I$ lies inside the inner box, at distance at least $1$ from its boundary. All points of $D_I$ are within distance $3.3\,\ell_j\le76\cdot2^h\sigma/m\le0.08\,\sigma/(h+1)$ of the midpoint of $I$. This has three consequences. Annuli that belong to different $j$ are disjoint, because consecutive radii differ by $0.6\sigma/(h+1)$. All the annuli lie in $\{1.2\sigma\le|z-y|\le1.8\sigma\}$, so the edges in $E(D_I)$ have midpoints in $A_y(\sigma+1,2\sigma-1)$ if $\sigma_0\ge10$. For fixed $j$ the arcs can be divided into $c_0$ classes, with $c_0$ an absolute constant, such that the annuli of one class are disjoint.

Suppose $X_y^\sigma\ge k$ and fix $j$. Each crossing strand passes through some arc $I$ on the circle of radius $\rho_j$, and it reaches distance at least $0.2\sigma$ from there. So it contains an arc that crosses $D_I$, and different strands give disjoint arcs. If $n_I$ strands are assigned to $I$, then $K(D_I)\ge n_I/2$ by Lemma~\ref{lem:arcs}. Hence $\sum_IK(D_I)\ge k/2$, and for one of the $c_0$ classes the partial sum is at least $k/(2c_0)$. Call this event $\mathcal A_j$.

By Lemma~\ref{lem:clusters} there are $\theta>0$ and $C_2$ that depend only on $q$ such that $\fk[e^{\theta K(D_I)}\mid\text{edges outside }E(D_I)]\le C_2$. Conditioning successively on the annuli of a class gives, conditionally on all edges outside the annuli of level $j$,
\[
 \fk[\mathcal A_j\mid\cdot\,]\le c_0\,e^{-\theta k/(2c_0)}\,C_2^{\,m_j}\le c_0\,e^{-\theta k/(4c_0)},
\]
if $\mathsf B\ge4c_0\theta^{-1}\log C_2$, because $m_j\le k/\mathsf B$. The levels use disjoint sets of edges. Conditioning successively on the levels, we get $\fk[X_y^\sigma\ge k\mid\cdot\,]\le(c_0e^{-\theta k/(4c_0)})^h$, conditionally on the edges with midpoints outside $A_y(\sigma+1,2\sigma-1)$. Since $h\ge\frac12\log_2(k/\mathsf B)$, this is at most $C_1e^{-c_1k\log k}$.
\end{proof}

\subsection{Crossing numbers under a tilt}

\begin{proof}[Proof of Lemma~\ref{lem:tilt}]
Let $(y,\sigma)\in\cG$, and let $\zeta$ be the configuration on the edges whose midpoints are not in $A_y(\sigma+1,2\sigma-1)$. We first bound the effect of the tilt on the conditional law given $\zeta$. Let $X^+(\zeta)$ be the number of crossing strands of $A_y(4\sigma,12\sigma)$, which is determined by $\zeta$. For given $\zeta$ and any configuration on the remaining edges, a loop that does not pass through the midpoint of a remaining edge is determined by $\zeta$. A relevant loop that does pass through such a midpoint meets $B_{2\sigma}(y)$, so it has diameter at least $30\sigma$ and is not contained in $B_{12\sigma}(y)$. It therefore contains a crossing strand of $A_y(4\sigma,12\sigma)$, and there are at most $X^+(\zeta)$ such loops. So for given $\zeta$ the density $\Pi_w$ varies at most by the factor $Q^{X^+(\zeta)}$, and Lemma~\ref{lem:tail} gives
\begin{equation}\label{eq:condtail}
 \tP_w[X_y^\sigma\ge k\mid\zeta]\le Q^{X^+(\zeta)}\,C_1e^{-c_1k\log k}.
\end{equation}

Next we bound $X^+$ by crossing numbers at the smaller scale $\sigma/8$. Let $\mathcal Z$ be the set of $z\in\frac\sigma8\Z^2$ within distance $\sigma/8$ of $\partial B_{8\sigma}(y)$. Its cardinality is at most an absolute constant $n_1$. A crossing strand of $A_y(4\sigma,12\sigma)$ passes through a point $p$ of $\partial B_{8\sigma}(y)$ and reaches distance $4\sigma$ from $p$. If $z\in\mathcal Z$ is nearest to $p$, the strand contains a crossing strand of $A_z(\sigma/8,\sigma/4)$. This small annulus lies inside the large one, so different large strands contain different small ones. Hence
\begin{equation}\label{eq:Xplus}
 X^+\le\sum_{z\in\mathcal Z}X_z^{\sigma/8}.
\end{equation}

For $\sigma\ge\sigma_0$ let $\Psi(\sigma)$ be the supremum of $\tE_w[Q^{2n_1X_y^\sigma}]$ over all $y$ with $(y,\sigma)\in\cG$. It is finite by \eqref{eq:det}. If $\sigma<8\sigma_0$, then \eqref{eq:det} gives $\Psi(\sigma)\le Q^{16n_1C_0\sigma_0}$. Let $\sigma\ge8\sigma_0$ and $(y,\sigma)\in\cG$. Then $(z,\sigma/8)\in\cG$ for $z\in\mathcal Z$, since $|z-y|\le9\sigma$. By \eqref{eq:Xplus} and H\"older's inequality,
\[
 \tE_w[Q^{X^+}]\le\max_{z\in\mathcal Z}\tE_w[Q^{n_1X_z^{\sigma/8}}]\le\Psi(\sigma/8)^{1/2}.
\]
We take the expectation in \eqref{eq:condtail} and sum over $k$ with weights $Q^{2n_1k}$, which converges because of the factor $e^{-c_1k\log k}$. This gives
\[
 \Psi(\sigma)\le1+C_2\,\Psi(\sigma/8)^{1/2},\qquad C_2=C_2(q,Q).
\]
Let $C_3=\max(Q^{16n_1C_0\sigma_0},(1+C_2)^2)$. If $\Psi(\sigma/8)\le C_3$, then $\Psi(\sigma)\le(1+C_2)C_3^{1/2}\le C_3$. By induction on scales $\Psi\le C_3$ everywhere. Now \eqref{eq:condtail} gives $\tP_w[X_y^\sigma\ge k]\le C_1C_3^{1/2}e^{-c_1k\log k}$ for $\sigma\ge8\sigma_0$, and the lemma follows for every $n$. For $\sigma<8\sigma_0$ it follows from \eqref{eq:det}.
\end{proof}

\section{The lattice identity and its limit}\label{app:electric}

Here we prove Proposition~\ref{prop:electric}. The argument is that of \cite[Appendix~C]{PeiCoulomb}; we give it in full.

\subsection{The six-vertex model}

A six-vertex configuration is an orientation of the edges of $\Z^2$ with two edges pointing into each vertex. We give weight $c_6=2\cos(\lambda/2)$ to the vertices at which the orientations alternate, and weight $1$ to all others. For $1\le q<4$ we have $c_6\in[\sqrt3,2)$ and $\sqrt q=2\cos\lambda=c_6^2-2$. The height function $h$ is defined on faces up to an additive constant; crossing an edge from its right side to its left side increases it by one. We identify a face with the half-open unit square $Q_f=[k,k+1)\times[l,l+1)$, and call $f$ black if $k+l$ is even. The black faces, joined through the vertices they share, form a square lattice $G_\bullet$ of side $\sqrt2$. Its medial lattice is $\Z^2$. Let $\fk_\bullet$ be the critical random-cluster measure on $G_\bullet$ with cluster weight $q$. Its loops run along the edges of $\Z^2$.

Let $\mu_N$ be the six-vertex measure with these weights on the torus of side $2N$, without restriction on the numbers of arrows. Let $\varphi_N$ be the measure on loop configurations of the torus with weight $\sqrt q$ for each contractible loop and weight $2$ for each non-contractible loop. Lis proved the following for $c_6\in[\sqrt3,2]$.
\begin{enumerate}
\item[(L3)] $\varphi_N$ converges weakly to $\fk_\bullet$ \cite[Lemma~3.1]{Lis}.
\item[(L4)] $\mu_N$ converges weakly to a measure $\mu$ that is invariant and ergodic under every non-trivial translation, and for events $A$ and $B$ that depend on edges in finite boxes, $|\mu(A\cap B)-\mu(A)\mu(B)|$ is at most a constant that depends on the sizes of the boxes times a negative power of their distance \cite[Theorem~1.1]{Lis}.
\end{enumerate}

\begin{lemma}\label{lem:bkw}
Let $m$ be a real function on faces with finite support and total sum $0$. Then
\[
 \E_\mu\Bigl[\exp\Bigl(i\sum_fm(f)h(f)\Bigr)\Bigr]=\fk_\bullet\Bigl[\prod_\ell c\Bigl(\sum_{f\subset\Int\ell}m(f)\Bigr)\Bigr].
\]
\end{lemma}
\begin{proof}
Let $B$ be a box of faces that contains the support of $m$. On a large torus, height differences inside $B$ are well defined, so $X=\sum_{f\in B}m(f)h(f)$ is a function of the arrows. Orient the loops of a torus configuration. Each oriented loop contributes a height function in $B$, and $X=\sum_{\vec\ell}\Theta(\vec\ell)$, where $\Theta(\vec\ell)$ is linear in the contribution of $\vec\ell$. It changes sign when the loop is reversed, and it vanishes unless the loop uses an edge between two faces of $B$. In the coupling of \cite[(2.1)--(2.3)]{Lis} an oriented loop has weight $e^{i\lambda\omega}$, where $\omega=\pm1$ according to the orientation if the loop is contractible, and $\omega=0$ otherwise. Summing over orientations yields $\mu_N$ on the one hand and $\varphi_N$ on the other, and with $e^{iX}$ inserted it gives
\[
 \E_{\mu_N}[e^{iX}]=\varphi_N\Bigl[\prod_\ell\frac{\cos(\lambda\omega(\vec\ell)+\Theta(\vec\ell))}{\cos(\lambda\omega(\vec\ell))}\Bigr].
\]
The quotient does not depend on the choice of the orientation. All but a number of factors bounded in terms of $B$ equal $1$, and each factor is at most $1/\cos\lambda$ in absolute value. For a plane loop with $\omega=1$ the height contribution is $1$ inside and $0$ outside up to a constant, so its factor is $c(\sum_{f\subset\Int\ell}m(f))$.

Let $\mathcal T_R$ be the event that all loops through edges between faces of $B$ stay in a box of radius $R$. This is a local event, and on it the products for the torus and for the plane are the same bounded local function. All loops are finite under $\fk_\bullet$, so $\fk_\bullet[\mathcal T_R^c]\to0$ as $R\to\infty$. By (L3) and (L4), letting $N\to\infty$ and then $R\to\infty$ gives the claim.
\end{proof}

\subsection{Identification of the height measure}

Let $\mathsf P$ be the \emph{balanced} plane measure of \cite[Theorem~1.1]{OAI225} and \cite[Theorem~2.2]{DKLM}. It is the limit of six-vertex measures on tori conditioned to have as many left as right arrows in each vertical column of horizontal edges, where first the length and then the even width of the torus tends to infinity.

\begin{lemma}\label{lem:ident}
For $\sqrt3\le c_6\le2$ we have $\mu=\mathsf P$.
\end{lemma}
\begin{proof}
By \cite[Theorem~1.2]{PeiUnique}, for $1<c_6\le2$ the measure $\mathsf P$ is the only gradient Gibbs measure of the six-vertex model that is invariant and ergodic under translations and has slope zero. A closely related characterization is stated without proof after \cite[(6)]{DKLM}. We check these properties for $\mu$. Invariance and ergodicity are in (L4). The measures $\mu_N$ are invariant under reversal of all arrows, so $\mu$ is too, and the slope is zero. For a finite box $\Lambda$, the kernel $\gamma_\Lambda$ that resamples the arrows next to faces in $\Lambda$ is local, and $\mu_N\gamma_\Lambda=\mu_N$ for large $N$. Passing to the limit for local functions gives $\mu\gamma_\Lambda=\mu$. So $\mu$ is Gibbs.
\end{proof}

\subsection{The Gaussian limit}

\begin{theorem}[{\cite[Theorem~1.1(1)]{OAI225}}]\label{thm:gff}
Let $\sqrt3\le c_6<2$, and let $\chi$ be a compactly supported signed measure with $\chi(\R^2)=0$ and
\[
 \iint\log_+\frac1{|x-y|}\,|\chi|(\dd x)\,|\chi|(\dd y)<\infty.
\]
Let $h$ have law $\mathsf P$ and be constant on the squares $Q_f$, and let $h^{(\delta)}(x)=h(x/\delta)$. As $\delta\downarrow0$, $\int h^{(\delta)}\dd\chi$ converges in law to a centred Gaussian variable with variance $\sigma(c_6)^2\,\cE(\chi)$, where
\[
 \sigma(c_6)^2=\frac2{\arccos(1-c_6^2/2)}.
\]
\end{theorem}

The original is stated for $0<c_6\le2$ and for finitely many measures jointly. Appendix~\ref{app:input} describes what we checked of its proof. Since $1-c_6^2/2=-\cos\lambda$, we have $\sigma(c_6)^2=2/(\pi-\lambda)=\sigma_q^2$. Charge distributions satisfy the hypothesis, because the logarithm is integrable on circles.

\begin{proof}[Proof of Proposition~\ref{prop:electric}]
Let $S$ be the rotation by $\pi/4$ composed with multiplication by $\sqrt2$, let $v=(\frac12,\frac12)$ and $\tau(x)=Sx-v$. The map $S$ sends $\Z^2$ to $\{(k,l):k+l\text{ even}\}$ and the medial lattice of $\Z^2$ to $\Z^2+v$. So $\tau$ sends the medial lattice of $\Z^2$ to $\Z^2$ and the vertices of $\Z^2$ to the centres of the black faces, and it maps $\fk$ and its loops to $\fk_\bullet$ and its loops. The image $\tau_*\chi^T$ is a combination of circle measures, so it does not charge the edges of $\Z^2$, and the content of a loop is the mass of the faces that it encloses. Applying Lemma~\ref{lem:bkw} with $m(f)=\tau_*\chi^T(Q_f)$, and Lemma~\ref{lem:ident}, we get
\begin{equation}\label{eq:shift}
 \fk[A_{\chi^T}]=\E_{\mathsf P}\Bigl[\exp\Bigl(i\int h(Sx-v)\,\chi^T(\dd x)\Bigr)\Bigr].
\end{equation}

Let $\psi=S_*\chi$, which is again a neutral charge distribution, and $\delta=1/T$. Then
\[
 \int h(Sx-v)\,\chi^T(\dd x)=\int h^{(\delta)}\dd\psi+Y_T,\qquad Y_T=\int g(Tz)\,\psi(\dd z),\qquad g(z)=h(z-v)-h(z).
\]
The faces that contain $z-v$ and $z$ are equal or share a vertex. So $|g(z)|\le2$, and $g(z)$ depends on boundedly many arrows near $z$. By arrow reversal $\E_{\mathsf P}[g(z)]=0$. By Lemma~\ref{lem:ident} and (L4), $|\E_{\mathsf P}[g(z)g(z')]|\le4$, and it tends to $0$ uniformly as $|z-z'|\to\infty$. Hence
\[
 \E_{\mathsf P}[Y_T^2]\le\iint\bigl|\E_{\mathsf P}[g(Tz)g(Tz')]\bigr|\,|\psi|(\dd z)\,|\psi|(\dd z')\longrightarrow0
\]
by dominated convergence, because $|\psi|\otimes|\psi|$ does not charge the diagonal. So the shift does not change the limit in \eqref{eq:shift}, and by Theorem~\ref{thm:gff}, $\fk[A_{\chi^T}]\to\exp(-\frac12\sigma_q^2\cE(\psi))$. Finally $\cE(\psi)=\cE(\chi)$, since $S$ multiplies distances by $\sqrt2$ and $\chi$ is neutral.
\end{proof}

\section{The Gaussian limit: what is used, checked and repaired}\label{app:input}

Theorem~\ref{thm:gff} is the only statement of \cite{OAI225} that we use. We need it for each fixed $c_6\in[\sqrt3,2)$; constants in its proof may depend on $c_6$, and nothing here is uniform as $c_6\to2$. In this appendix $c=c_6$, $\Delta=1-c^2/2$, and page and equation numbers refer to version~1 of \cite{DKLM}.

\subsection{Status of the proof}

The proof in \cite{OAI225} has four parts for this range of $c$.
\begin{enumerate}
\item[(1)] A plane state $\varrho$ is constructed with the Bethe ansatz as the limit of cylinder states with slightly unequal numbers of left and right arrows, and it minimizes the free energy.
\item[(2)] $\varrho$ is the balanced measure $\mathsf P$ of \cite[Theorem~2.2]{DKLM}.
\item[(3)] The height function under $\mathsf P$ converges to a multiple of the Gaussian free field. The multiple is positive and finite, but its value is not computed.
\item[(4)] The multiple is $\sigma(c)$, by \cite[Theorems~4.3 and~4.4]{DKLM}.
\end{enumerate}
We checked parts (1) to (4) line by line for $\sqrt3\le c<2$, including the proofs in \cite{DKLM} of the statements that are used: Theorems 2.2, 4.3, 4.4, 4.9, 4.10, 16.4, 17.1 and~19.7. All of this was done with AI tools, in separate passes, with a second pass over the arguments that we had to supply. Published results were taken as stated. These are mainly the circuit estimate \cite[Theorem~1.4]{DKMO}, the asymptotics of the free energy \cite{DKKMT}, the determinant and norm formulas of the Bethe ansatz that are cited in \cite{OAI225}, and results of \cite{Sheffield} on gradient Gibbs measures. This is not a substitute for refereeing.

For this range of $c$, convergence to the Gaussian free field is also the main theorem of \cite{DKLM}. We do not use it for part (3), because its proof relies on the asymptotic rotation invariance of the correlation functions \cite[Theorem~4.1]{DKLM}, which is quoted there from work in preparation.

The rest of the appendix lists the places where the printed proofs need a repair for our use. The statements remain as printed, except that constants may depend on $c$.

\subsection{Repairs to \texorpdfstring{\cite{OAI225}}{the first preprint}}

\begin{enumerate}
\item[(A1)] \emph{Part (2).} The text identifies $\varrho$ with $\mathsf P$ through a remark that follows equation (6) of \cite{DKLM} and is not proved there. We use the variational characterization in \cite[Section~1]{PeiUnique} instead: for $1<c\le2$, $\mathsf P$ is the only translation-invariant measure that minimizes the specific free energy. By part (1) this gives $\varrho=\mathsf P$. The proof in \cite{PeiUnique} does not use \cite{OAI225}.
\item[(A2)] \emph{Part (1), inverse bounds.} Let $h_0=1-2\lambda/\pi<1$ be the norm of the limiting kernel. The bounds for the inverse of the Gaudin matrix, and the similar bounds in the section on weighted flags, are written for regular fillings. They are needed along the sequence of cylinders of even circumference $L$ with $L/2-\lfloor L^\varepsilon\rfloor$ right arrows. Along that sequence the root density is at least of order $m_L\asymp L^\varepsilon$ in every counting cell. A quadrature estimate then bounds the norm of the discretized kernel by $h_0+C/m_L$, and the inverse by $(1-h_0-C/m_L)^{-1}$. The arguments of the text apply with these bounds.
\item[(A3)] \emph{Part (1), existence of the roots.} The text asserts that the root equations have solutions uniformly along the deformation of the anisotropy parameter from $\lambda$ to the free-fermion value $\pi/2$. The kernel norm is at most $h_0$ along this interval, so one contraction radius and one threshold for $L$ serve all parameters, and the solution depends continuously on the parameter. The Bethe vector does not vanish, and it is an eigenvector of a symmetric irreducible matrix, whose extreme eigenvalue is simple. Hence its normalized overlap with the Perron vector is $0$ or $1$ and is continuous. It is $1$ at the free-fermion point, so it is $1$ throughout.
\item[(A4)] \emph{Part (1), the exponent $\varepsilon$.} The construction needs $0<\varepsilon<\varepsilon_0$ for some $\varepsilon_0(c)>0$ that is determined by the decay rates in the text. By (A1) the limit does not depend on the choice.
\item[(A5)] \emph{Part (3).} In the lemma on separated blocks, the $L^{2k}$ norms of the reflected factors are also needed. They are bounded by the same corollary, because the reflection of a block is again a block. Also, the first moment of increments under $\varrho$ vanishes because $\varrho=\mathsf P$ is invariant under arrow reversal.
\end{enumerate}

\subsection{Repairs to \texorpdfstring{\cite{DKLM}}{the second preprint}}

\begin{enumerate}
\item[(B1)] \emph{Theorem 2.2} (existence of $\mathsf P$ and invariance under the symmetries of $\Z^2$). In the comparison of the torus and the plane, (322) and (323) need an argument. For (322), write the indicator that the height gain around the torus is divisible by $8$ as an average of eighth roots of unity raised to that gain. For (323), use positive association and a lower bound for the conditional probability of a single open edge. The positive association on the torus, for which the text refers to another paper, can be proved as in the plane. The invariance under the symmetries of $\Z^2$ is not argued. For translations and reflections it follows from that of the weights, and for rotations from (306), where $\mathsf P$ is obtained as a limit over arbitrary domains.
\item[(B2)] \emph{Theorem 16.4} (circuit estimate). The constant is said to be independent of $c$. The source \cite[Theorem~1.4]{DKMO} gives a constant that depends on $c$, and this is all we use. In the proof, the inclusion (297) of circuits in a shifted annulus is asserted. It follows because heights change by $1$ between neighbouring faces: the two circuits have heights $24$ and $26$, the height is at most $1$ in absolute value on a circuit near the outer boundary and at least $100$ on a circuit near the inner boundary, so both circuits stay at distance at least $5$ from the boundary of the annulus.
\item[(B3)] \emph{Theorem 4.10} (flip domination) \emph{and its use in Section 25.} It holds for circuits of faces. It fails for circuits of even faces with constant height, for which it is used in (475) and (477). One can pass to a circuit of faces next to it. This costs a shift of the height by at most $2$, which does not affect the limit (447). In Lemma 25.7 the circle must have radius $\alpha r/(2\delta_n)$, so that it lies inside the circuit, and the inclusion in (476) should read $C_\ell\subset C_{\ell-4}$. The ratio in (471) is at least a constant divided by $k$, which is enough. In Definition 4.2, $I/(ML)$ should read $I/L$.
\item[(B4)] \emph{Theorem 19.7 and Section 20.} The finite-energy bounds used there hold for each fixed $c>1$: given all other variables, an even spin takes a given sign with probability at least $1/(1+8c^4)$, and an edge between equal spins is open with probability at least $1/c$ and closed with probability at least $(c-1)/(c+1)$. Lemma 19.1 can be proved without Lemma 19.4, by exploring one arm and using positive association and Corollary 16.6. The induction in Lemma 20.10 must be carried out for several disjoint domains jointly.
\item[(B5)] \emph{Theorem 4.3.} Its proof uses Proposition 25.1, which is quoted from the literature, and Lemma 26.4. For the first we give a direct proof of the form that is needed, Proposition~\ref{prop:c1}. We replace the second by Proposition~\ref{prop:c2}.
\end{enumerate}

Let $f$ be the free energy of \cite[Definition~4.2]{DKLM}, a function of the slope in one direction. Let $\mathrm{Circuit}^{+g}(\mathsf A_{\rho,L})$ be the event (433): two even constant-height circuits wind around the slit $[-\rho L,\rho L]\times\{0\}$ inside the rectangle $[-(\rho+1)L,(\rho+1)L]\times[-L,L]$, the outer of them is the outermost such circuit, and the inner is higher by at least $g$.

\begin{proposition}\label{prop:c1}
Let $1\le c\le2$, $\alpha\in(0,1)$ and $\rho\in\N$. Then, as $L\to\infty$ through the integers,
\begin{align*}
 \limsup_{L\to\infty}\frac1{4\rho L^2}\log\mathsf P[\mathrm{Circuit}^{+\alpha L}(\mathsf A_{\rho,L})]&\le f(\alpha)-f(0),\\
 \liminf_{L\to\infty}\frac1{4\rho L^2}\log\mathsf P[\mathrm{Circuit}^{+\alpha L}(\mathsf A_{\rho,L})]&\ge f(\alpha)-f(0)-\frac{f(0)}\rho .
\end{align*}
\end{proposition}

As $\rho\to\infty$ this gives \cite[Proposition~25.1]{DKLM}, with the inner limit over $L$ read as an upper or as a lower limit. For its proof the text refers to general variational principles in the literature. Here the statement is needed for the plane measure, for the free energy defined through transfer matrices, and for this particular event, and we used a direct proof. We do not claim that Proposition~25.1 is wrong or that it cannot be deduced from those references.

\emph{Outline.} For the upper bound, each of the $2\rho L$ columns of faces that meet the slit contains, on the event, one segment above and one below the slit across which the height changes by exactly $g'=2\lceil\alpha L/2\rceil$. There are at most $L^{8\rho L}$ choices of all these segments. For a fixed choice, the probability is at most a product over columns of $\|\mathsf P_0\mathsf Q_x\mathsf V\mathsf P_0\|/\Lambda_0$, where $\mathsf V$ is the transfer matrix, $\Lambda_0$ its largest eigenvalue in the balanced sector, $\mathsf P_0$ the projection to that sector and $\mathsf Q_x$ the projection to the prescribed height changes. One cuts the column at the ends of the two segments. This changes norms by bounded factors. Let $\Lambda^{(j)}_\ell$ be the largest eigenvalue for circumference $\ell$ and total height change $j$. Then
\[
 \Lambda^{(i)}_\ell\,\Lambda^{(j)}_{\ell'}\le2\,\Lambda^{(i+j)}_{\ell+\ell'+2},\qquad \Lambda^{(j)}_\ell\le\Lambda^{(0)}_\ell\quad(\ell\text{ even}).
\]
With these inequalities the pieces are glued together again, and each column costs at most $\exp\{2L(f(\alpha)-f(0))+o(L)\}$. For the lower bound, (B2) gives a constant-height circuit near the outer boundary at bounded cost. Inside it one prescribes a height profile that rises by $\alpha'L$ from the top and the bottom of the rectangle to the slit, for some $\alpha'>\alpha$ close to $\alpha$. It is built from cells of width $\varepsilon L$ and their reflections, and its weight is bounded below by powers of $\Lambda^{(j)}_\ell$. Positive association of heights allows the comparison with the boundary condition on the circuit. The two ends of the rectangle, of width $L$ each, give the error $f(0)/\rho$.

\begin{proposition}\label{prop:c2}
Let $1<c\le2$. In the notation of \cite[(505)--(508)]{DKLM}, with $\mu_{\Z^2}$ the spin measure of \cite[Theorem~17.1]{DKLM}, there is $c_1(c)\in(0,1)$ such that for all even $\rho,k,N,\rho',n\ge2$ with $k\ge100$ and $N/k\ge100$,
\[
 \mu_{\Z^2}\Bigl[\bigcap_{i=2}^{2n\rho'-1}\bigl\{\#\mathrm{Ridge}_{k-4}(R_i,a_i,b_i)\ge2n\bigr\}\Bigr]\ge c_1^{\,k^2n^2\rho'}\,\mu_{\Z^2}\bigl[\#\mathrm{Ridge}_k(R_{\mathrm{Large}},a_1,b_{2n\rho'})\ge2n\bigr].
\]
\end{proposition}

This replaces \cite[Lemma~26.4]{DKLM}. It has another constant and leaves out the two end rectangles. Both changes are harmless. The constant enters only through terms $C(c)k^2$ and $C(c)/(\rho+1)$ in place of explicit multiples of $\log c_{\mathrm{circuit}}$, and through the parameter $t_\varepsilon$ in (527), where $\log c_{\mathrm{circuit}}$ must be replaced by a constant that depends on $c_1$. The two end rectangles are a fraction $1/(n\rho')$ of all rectangles, and $n\to\infty$.

\emph{Outline.} The printed proof applies the partial circuit estimate, Lemma 19.4, to unexplored domains whose boundary can carry several alternating arcs of the two percolations. The proof of that lemma is written for domains with one arc of each percolation. We do not claim that the statement of either lemma is false. Instead one explores as in the text, but also reveals completely the shielded components that do not cross their rectangle, and one compares each remaining unexplored domain $\mathcal U$ with a large domain $D\supset\mathcal U$ whose boundary condition is unfavourable. The comparison is as follows. Suppose that the unfavourable arcs of $\partial\mathcal U$ all lie on $\partial D$. Then the conditional probability of an increasing event inside $\mathcal U$, given the exploration, is at least its probability under $\mu^-_D$. In fact the weights of the two laws differ by a factor $2^r$, where $r$ is built from numbers of connected components of graphs on the boundary arcs. The exponent $r$ is increasing in the configuration inside $\mathcal U$, by submodularity of the rank function of a graph, and positive association gives the claim. No constant is lost in this step, whatever the number of arcs. This matters because a strip can contain of order $nN$ thin domains. The separating paths in all these domains are then built from circuits given by Theorem 16.4. Their number is controlled by the total area of disjoint regions, and the total cost per strip is $e^{-Cnk}$.

The full proofs of Propositions~\ref{prop:c1} and~\ref{prop:c2} are long. They are in the supplement \cite{PeiSupplement}, which is published together with this paper. It is unrefereed, its proofs were developed with AI tools, and no person has checked them. The two propositions enter only in the value of $\sigma(c)$ in part~(4). Without that value, our proof gives Theorems~\ref{thm:main} and~\ref{thm:arm} with $\frac\kappa{8\pi^2}$ replaced by $\sigma(c)^2/(4\pi)$, where $\sigma(c)$ is the multiple in part~(3).

\subsection{Other inputs}

\begin{enumerate}
\item[(C1)] In the proof of \cite[Lemma~3.1]{Lis}, the condition that a configuration has at most one infinite cluster must be required after closing the edges of the given finite box. It holds almost surely for every subsequential limit, by the Burton--Keane argument for translation-invariant measures and finite energy. The proof also uses that there is at most one infinite interface, which follows from the same fact. The statement is unchanged.
\item[(C2)] The results of \cite{PeiUnique} use \cite{DKLM}, in particular Theorems 2.2, 16.4 and~17.1, with (B1) and (B2), and published results on gradient Gibbs measures. The proof of \cite[Theorem~1 and Corollary~2]{PeiFew} uses \cite{DST} and \cite{DM}. Both preprints are unrefereed, and their proofs have been checked with AI tools only.
\end{enumerate}


\begin{thebibliography}{99}\raggedright
\setlength{\itemsep}{2pt}
\bibitem{AA} A. Aharony and J. Asikainen. Fractal dimensions and corrections to scaling for critical Potts clusters. \emph{Fractals} 11 (2003), suppl.~1, 3--7. \doi{10.1142/S0218348X03001665}. Locators refer to \arxiv{cond-mat/0206367v2}.
\bibitem{BKW} R.~J. Baxter, S.~B. Kelland and F.~Y. Wu. Equivalence of the Potts model or Whitney polynomial with an ice-type model. \emph{J. Phys. A} 9 (1976), 397--406. \doi{10.1088/0305-4470/9/3/009}.
\bibitem{CardyZiff} J. Cardy and R.~M. Ziff. Exact results for the universal area distribution of clusters in percolation, Ising, and Potts models. \emph{J. Stat. Phys.} 110 (2003), 1--33. \doi{10.1023/A:1021069209656}, \arxiv{cond-mat/0205404}.
\bibitem{Chen} H.-B. Chen, H. Duminil-Copin, T. He, F. Jacopin, D. Krachun, I. Manolescu and J. Xia. Critical exponents for planar random-cluster model with cluster-weight $q=4$. \arxiv{2605.30030v1}, 2026.
\bibitem{denNijs} M.~P.~M. den Nijs. Extended scaling relations for the magnetic critical exponents of the Potts model. \emph{Phys. Rev. B} 27 (1983), 1674--1679. \doi{10.1103/PhysRevB.27.1674}.
\bibitem{DKMO} H. Duminil-Copin, A.~M. Karrila, I. Manolescu and M. Oulamara. Delocalization of the height function of the six-vertex model. \emph{J. Eur. Math. Soc.} 26 (2024), 4131--4190. \doi{10.4171/jems/1436}.
\bibitem{DKKMT} H. Duminil-Copin, K.~K. Kozlowski, D. Krachun, I. Manolescu and T. Tikhonovskaia. On the six-vertex model's free energy. \emph{Comm. Math. Phys.} 395 (2022), 1383--1430. \doi{10.1007/s00220-022-04459-x}.
\bibitem{DKLM} H. Duminil-Copin, K.~K. Kozlowski, P. Lammers and I. Manolescu. Gaussian free field convergence of the six-vertex model with $-1\le\Delta\le-\frac12$. Preprint, \arxiv{2603.06268v1}, 2026.
\bibitem{DM} H. Duminil-Copin and I. Manolescu. Planar random-cluster model: scaling relations. \emph{Forum Math. Pi} 10 (2022). \doi{10.1017/fmp.2022.16}. Locators refer to \arxiv{2011.15090v1}.
\bibitem{DCP} H. Duminil-Copin and R. Panis. New lower bounds for the (near) critical Ising and $\varphi^4$ models' two-point functions. \emph{Comm. Math. Phys.} 406 (2025). \doi{10.1007/s00220-025-05236-2}. Locators refer to \arxiv{2404.05700v2}.
\bibitem{DST} H. Duminil-Copin, V. Sidoravicius and V. Tassion. Continuity of the phase transition for planar random-cluster and Potts models with $1\le q\le4$. \emph{Comm. Math. Phys.} 349 (2017), 47--107. \doi{10.1007/s00220-016-2759-8}. Locators refer to \arxiv{1505.04159v1}.
\bibitem{LSW} G.~F. Lawler, O. Schramm and W. Werner. One-arm exponent for critical 2D percolation. \emph{Electron. J. Probab.} 7 (2002), no.~2, 1--13. \doi{10.1214/EJP.v7-101}.
\bibitem{Lis} M. Lis. On delocalization in the six-vertex model. \emph{Comm. Math. Phys.} 383 (2021), 1181--1205. \doi{10.1007/s00220-021-03949-8}. Locators refer to \arxiv{2004.05337v2}.
\bibitem{MWW} J. Miller, S.~S. Watson and D.~B. Wilson. Extreme nesting in the conformal loop ensemble. \emph{Ann. Probab.} 44 (2016), 1013--1052. \doi{10.1214/14-AOP995}. Locators refer to \arxiv{1401.0217v3}.
\bibitem{Nienhuis} B. Nienhuis. Critical behavior of two-dimensional spin models and charge asymmetry in the Coulomb gas. \emph{J. Stat. Phys.} 34 (1984), 731--761. \doi{10.1007/BF01009437}.
\bibitem{OAI223a} OpenAI. Square-lattice FK interfaces and nested loops for $1\le q<4$. OpenAI Math Release, September 23, 2026. AI-produced preprint, unrefereed. \href{https://github.com/openai/math/blob/4eaee87/preprints/Square-lattice-FK-interfaces-and-nested-loops-for-1-leq-q-lt-4-September-23-2026/paper.pdf}{PDF at commit \texttt{4eaee87}}.
\bibitem{OAI223b} OpenAI. Natural occupation measures for critical square-lattice FK interfaces. OpenAI Math Release, October 5, 2026. AI-produced preprint, unrefereed. \href{https://github.com/openai/math/blob/4eaee87/preprints/Natural-Occupation-Measures-for-Critical-Square-Lattice-FK-Interfaces-October-5-2026/natural-occupation-measures-critical-square-lattice-fk-interfaces.pdf}{PDF at commit \texttt{4eaee87}}.
\bibitem{OAI225} OpenAI. The Gaussian free field limit of the balanced six-vertex model with variance multiplier $1/\arcsin(c/2)$. OpenAI Math Release, September 23, 2026. AI-produced preprint, unrefereed. \href{https://github.com/openai/math/tree/4eaee87548250b2682affda7d05d947c05554bae/preprints/The-Gaussian-free-field-limit-of-the-balanced-six-vertex-model-with-variance-multiplier-1-over-arcsin-c-over-2-September-23-2026}{Source at commit \texttt{4eaee87}}.
\bibitem{PeiCoulomb} Y.~R. Pei. Coulomb-gas identities for conformal loop ensembles and lattice three-point nesting. Preprint, Zenodo, 2026. \doi{10.5281/zenodo.24292816}.
\bibitem{PeiFew} Y.~R. Pei. Few surrounding loops in the critical planar random-cluster model. Preprint, Zenodo, 2026. \doi{10.5281/zenodo.25133735}.
\bibitem{PeiSupplement} Y.~R. Pei. Supplement to this paper: proofs of Propositions C.1 and C.2. File \texttt{appendix-full-proofs.pdf} in the same record, 2026. \doi{10.5281/zenodo.25556989}.
\bibitem{PeiThermal} Y.~R. Pei. Mixing-rate and thermal exponents for planar random-cluster models. Preprint, \arxiv{2612.12312v1}, 2026.
\bibitem{PeiUnique} Y.~R. Pei. Closing the identification step in the GFF limit: Uniqueness of the zero-slope six-vertex phase for $-1\le\Delta<1/2$. Preprint, Zenodo, 2026. \doi{10.5281/zenodo.24201896}.
\bibitem{SSW} O. Schramm, S. Sheffield and D.~B. Wilson. Conformal radii for conformal loop ensembles. \emph{Comm. Math. Phys.} 288 (2009), 43--53. \doi{10.1007/s00220-009-0731-6}.
\bibitem{Sheffield} S. Sheffield. Random surfaces. \emph{Ast\'erisque} 304 (2005). \doi{10.24033/ast.697}.
\bibitem{Wu} T.~T. Wu. Theory of Toeplitz determinants and the spin correlations of the two-dimensional Ising model. I. \emph{Phys. Rev.} 149 (1966), 380--401. \doi{10.1103/PhysRev.149.380}.
\bibitem{Yao16} C.-L. Yao. Limit theorems for critical first-passage percolation on the triangular lattice. \emph{Stochastic Process. Appl.} 128 (2018), 445--460. \doi{10.1016/j.spa.2017.05.002}.
\bibitem{Yao18} C.-L. Yao. Asymptotics for 2D critical and near-critical first-passage percolation. \emph{Probab. Theory Related Fields} 175 (2019), 975--1019. \doi{10.1007/s00440-019-00908-2}. Lemma~16 of \arxiv{1806.03737v2}.
\end{thebibliography}
\end{document}